\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Cl}{Cl}

\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\adj}{adj}
\title{Nonmonogenic number fields arising from binary forms}
\author{Ashvin A. Swaminathan}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that, for every $n\ge3$, a positive lower proportion of integral binary $n$-ic forms, ordered by height, define maximal orders that are not monogenic although their index forms represent the same sign, $1$ or $-1$, over $\R$ and over $\Z_p$ for every prime $p$; in particular, these orders have no local obstruction to monogenicity. As a consequence, there are $\gg_nX^{1/2+1/(n-1)}$ isomorphism classes of such fields of degree $n$ with Galois group $S_n$ and absolute discriminant less than $X$, and for even $n\ge4$ these fields may be required to have infinite $2$-class field towers. The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}



\section{Introduction}\label{sec:intro}

Every number field $K$ is generated over $\Q$ by a single algebraic integer. Can one choose such an integer $\alpha$ so that
\[
\OO_K=\Z[\alpha]?
\]
A field for which this is possible is called \emph{monogenic}; equivalently, if $n=[K:\Q]$, then $1,\alpha,\ldots,\alpha^{n-1}$ is an integral basis of $K$. Every quadratic field is monogenic. Already in degree three there is a simple reason why a field may fail to be monogenic: if $2$ splits completely in $K$, then $\OO_K/2\OO_K\simeq\F_2^3$, and no element generates this algebra over $\F_2$, since two of its three coordinates must coincide. How often does monogenicity fail when there is no local obstruction of this kind?

To make the question precise, choose an integral basis $1,\omega_1,\ldots,\omega_{n-1}$ of $K$, and for $\alpha=\sum_iw_i\omega_i$ set
\[
I_K(w)=\det(1,\alpha,\ldots,\alpha^{n-1}),
\]
where the columns are expressed in the chosen basis. Adding an integer to $\alpha$ leaves the determinant unchanged. The resulting \emph{index form} is homogeneous of degree $\binom n2$, and
\[
|I_K(w)|=[\OO_K:\Z[\alpha]]
\]
whenever $\Q(\alpha)=K$. Thus $K$ is monogenic if and only if $I_K$ represents $1$ or $-1$ over $\Z$. Following Alp\"oge, Bhargava and Shnidman \cite{ABS3,ABS4}, we say that there is \emph{no local obstruction to monogenicity} if, for some $\varepsilon\in\{1,-1\}$, the equation $I_K(w)=\varepsilon$ has a solution over $\R$ and over $\Z_p$ for every prime $p$. The sign is chosen once for the field; since a change of integral basis may reverse all the signs simultaneously, the condition is intrinsic. Asking only that each $\OO_K\otimes\Z_p$ be generated by one element amounts to asking that $I_K$ represent some $p$-adic unit.

Alp\"oge, Bhargava and Shnidman proved that a positive proportion of cubic fields, and also of quartic fields, are nonmonogenic despite having no local obstruction to monogenicity \cite{ABS3,ABS4}; they ordered fields up to isomorphism by absolute discriminant. We consider a family available in every degree, namely the fields whose rings of integers arise from integral binary forms. To an integral binary $n$-ic form
\[
f(X,Y)=a_0X^n+a_1X^{n-1}Y+\cdots+a_nY^n
\]
we associate the ring $R_f$ of global functions on the subscheme $S_f=\Proj(\Z[X,Y]/(f))$ of $\PP^1_\Z$ \cite{Nakagawa,Wood}. For $f$ irreducible over $\Q$, this is an order in the field obtained by adjoining a root of $f(X,1)$, and its discriminant is the discriminant $\Delta(f)$ of $f$. If $a_0=1$, the scheme $S_f$ lies in the affine chart $Y\ne0$, and $R_f=\Z[X]/(f(X,1))$ is monogenic. What happens when the leading coefficient is allowed to vary?

\subsection{Main results}\label{sec:intro-results}

We order forms by the height $H(f)=\max_i|a_i|$, counting each coefficient vector once. Let $\mathcal B_n(B)$ be the set of integral forms with $H(f)\le B$, let $\mathcal M_n(B)$ be the subset of forms for which $R_f$ is the ring of integers of a degree-$n$ field, and put $M_n(B)=|\mathcal M_n(B)|$. For $n\ge3$, Bhargava, Shankar and Wang \cite[Theorem~2]{BSW} proved that
\[
\lim_{B\to\infty}\frac{M_n(B)}{|\mathcal B_n(B)|}=\frac1{\zeta(2)\zeta(3)}.
\]
Write $I_f$ for the index form of $R_f$, and let $G_n(B)$ count the forms in $\mathcal M_n(B)$ for which, for some $\varepsilon\in\{1,-1\}$,
\begin{equation}\label{eq:condition}
I_f(\Z^{n-1})\cap\{1,-1\}=\varnothing,\qquad I_f(w_v)=\varepsilon\quad(w_v\in A_v^{n-1},\ \text{all }v),
\end{equation}
where $A_\infty=\R$ and $A_p=\Z_p$. Our main result is the following.

\begin{theorem}\label{thm:main}
For every fixed $n\ge3$, we have $G_n(B)\gg_nB^{n+1}$. In particular, a positive lower proportion of the forms defining maximal orders give nonmonogenic fields with no local obstruction to monogenicity. For $n=1,2$, we have $G_n(B)=0<M_n(B)$ for all $B\ge1$.
\end{theorem}

The restriction to binary forms is significant even in degree four: the quartic fields constructed in \cite[Section~1]{ABS4} have rings of integers that admit no binary quartic presentation, whereas here every field comes with such a presentation. A field can occur many times in our count, but we obtain the following consequence for distinct fields.

\begin{corollary}\label{cor:fields}
For each $n\ge3$, there are
\[
\gg_nX^{1/2+1/(n-1)}
\]
isomorphism classes of degree-$n$ fields $K$ with $|\Disc K|<X$ and Galois closure group $S_n$ for which $\OO_K$ arises from a binary form and is nonmonogenic with no local obstruction to monogenicity. We may require that $K$ have one real embedding for odd $n$, two for $n=4$, and none for even $n\ge6$.
\end{corollary}

The exponent is the one obtained in \cite[Theorem~3]{BSW} for the count of $S_n$-fields without the conditions on monogenicity. In even degree, the primes used in our construction also give independent unramified quadratic extensions.

\begin{corollary}\label{cor:tower}
For every even $n\ge4$ and every integer $r\ge1$, the bound in Corollary~\ref{cor:fields} holds with the additional requirements that $\dim_{\F_2}\Cl(K)[2]\ge r$ and that $K$ have an infinite $2$-class field tower. The implied constant may depend on $n$ and $r$.
\end{corollary}

In Section~\ref{sec:fields} we also show that, in suitable families defined by local conditions, the proportion of nonmonogenic orders is at least $1-\epsilon$ in even degree and $181/256-\epsilon$ in odd degree (Corollary~\ref{cor:most}), and that $\Spec\OO_K$ embeds in $\PP^1_\Z$ but not in $\A^1_\Z$, although it embeds in $\A^1_{\Z_p}$ for every $p$ (Corollary~\ref{cor:embed}).

\subsection{Background}\label{sec:intro-background}

Gy\H{o}ry proved that the generators of a power integral basis of a number field are finite in number up to equivalence \cite{Gyory}; the monographs of Evertse and Gy\H{o}ry \cite{EG} and of Ga\'al \cite{Gaal} develop the theory and resolution of index form equations. For quartic orders, Bhargava bounded the number of monogenizations uniformly \cite{Bhargava-quartic-monog}, and Akhtari bounded it through quartic index form equations and Thue equations \cite{Akhtari-quartic}. Monogenic fields are nevertheless plentiful: Bhargava, Shankar and Wang showed that there are $\gg X^{1/2+1/n}$ monogenic $S_n$-fields of degree $n$ with absolute discriminant less than $X$ \cite{BSW1}. Monogenicity also changes arithmetic statistics. Siad showed that monogenicity alters the average $2$-torsion in class groups, in odd and in even degree \cite{Siad1,Siad2}; Bhargava, Shankar and Swaminathan bounded the second moment of the $2$-class group of monogenized cubic fields \cite{BSSw}. Rings defined by binary forms, which include the monogenic rings as those with $a_0=1$, are studied further in \cite{Swaminathan-param,BEGRS}. The question here is complementary: among the rings $R_f$ that are maximal and locally monogenic with a common sign, how many fail to be monogenic?

\subsection{The index equation and the Thue equation}\label{sec:intro-thue}

There is a close connection with the work of Akhtari and Bhargava \cite{AB} on failures of the integral Hasse principle for Thue equations. In the basis of Lemma~\ref{lem:wood} we have
\[
I_f(x^{n-2},x^{n-3}y,\ldots,y^{n-2})=f(x,y)^{\binom{n-1}2}.
\]
For cubics this identifies the two forms. In higher degrees an integral solution to $f(x,y)=1$ still gives a power integral basis, but the identity tests only a two-variable specialization of the index form \cite[Theorem~3.2.4]{Fess}. To prove nonmonogenicity one must rule out solutions to \emph{both} index equations in all $n-1$ variables. Moreover, maximality under binary substitutions in \cite{AB} is a different condition from maximality of $R_f$ as an order.

For odd $n$ our construction gives simultaneous failures of the integral Hasse principle for $f=1$ and $I_f=1$. For even $n$ we exhibit a prime at which $I_f$ represents $1$ although $f$ represents neither sign. We return to these distinctions in Section~\ref{sec:fields-thue}.

\subsection{Method of proof}\label{sec:intro-method}

In Section~\ref{sec:index} we compute the full index form of $R_f$. In Section~\ref{sec:local} we show that, for $p$ sufficiently large in terms of $n$, the condition $p^2\nmid\Delta(f)$ suffices for $f$ to represent $1$ over $\Z_p$. The squarefree sieve of \cite{BSW} then allows us to impose separate conditions at finitely many primes while retaining a positive proportion of all forms.

For cubics we start with the fields of \cite{ABS3}. To obtain a form of height $O(B)$ from a field of discriminant $O(B^4)$, we need a suitably short basis modulo $\Z$. By the equidistribution theorem of Bhargava and Harron \cite{BH}, the fields whose projected lattices are too thin account for less than half the lower bound in \cite{ABS3}. Choosing one basis for each remaining field proves the cubic case in Section~\ref{sec:cubic}.

In higher degrees we first construct a positive proportion of forms defining maximal orders with no local obstruction, and then bound from above the number of monogenic orders in this family, counted with their presentations. The difficulty is that a generator, if one exists, need not have controlled height. We therefore count auxiliary objects whose invariants are controlled by the coefficients of $f$, independently of the generator.

For quartics the index form is a determinant attached to a pencil of ternary quadratic forms. In Section~\ref{sec:quartic} we fix the cubic resolvent polynomial and bound the number of monogenic quartics in terms of nontrivial square classes in the cubic field. Each such class gives two choices of lattice at each of $k$ selected primes, hence at least $2^k$ distinct auxiliary quartic orbits. An upper bound for these orbits, with their local conditions, makes the monogenic proportion arbitrarily small as $k$ increases.

For $n\ge5$, a power basis in $z$ gives a perfect pairing, by taking the coefficient of $z^{n-1}$ in a product. Multiplication by a fixed element of $R_f$ is self-adjoint for this pairing, and its characteristic polynomial recovers $f$ once $a_0$ is known. We count the resulting integral symmetric matrices up to isometry. At primes dividing $a_0$ their reductions have rank at most one, a restriction essential to obtaining the correct power of $B$.

In odd degree (Section~\ref{sec:odd}), two further primes suffice. At each of them the factors of the reduced algebra are indexed by all elements of the residue field. A generator must permute these elements, which forces the square class of the pairing on every factor. We compute the resulting saving and compare it with the real covolume. In even degree (Section~\ref{sec:even}), the corresponding character condition alone gives no saving. We instead descend to a pairing whose multiplier is not a rational multiple of a square. Varying the ideal on which the pairing is defined then gives at least $2^s$ inequivalent integral models at $s$ selected primes. The descent also gives the rank bound needed to control the cusp in the orbit count. Section~\ref{sec:fields} combines the four cases and passes from forms to fields.

The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.

\subsection{Notation and conventions}\label{sec:intro-notation}

Throughout, $p$ denotes a rational prime and $v_p$ the $p$-adic valuation with $v_p(p)=1$; a probability on $\Z_p^d$ refers to additive Haar measure of total mass one. For a $\Z$-lattice $L$ in a rational vector space $V$ we write $L_p=L\otimes_\Z\Z_p$, viewed inside $V\otimes_\Q\Q_p$. We use Hensel's lemma in its usual simple-root, coprime-factor and valuation forms; in particular, $H\in\Z_p[T]$ has a root if $v_p(H(u))>2v_p(H'(u))$ for some $u\in\Z_p$. In the simple-root case one lifts a root modulo $p^j$ to one modulo $p^{j+1}$ by adding $p^jc$ and solving a linear equation for $c\bmod p$ with coefficient $H'(u)$; convergence then gives the root. We write $F\ll G$ or $F=O(G)$ if $|F|\le CG$ for a constant $C>0$, with subscripts indicating the parameters on which $C$ may depend, and $F\asymp G$ if $F\ll G\ll F$.

\section{The index form of a binary form}\label{sec:index}

All later sections use the index form of $R_f$ in one fixed basis. We record how it changes with the basis, then compute it in the basis attached to the coefficients of $f$.

\begin{lemma}\label{lem:basis-change}
In a maximal order $R$ of a degree-$n$ field, $1$ extends to an integral basis. The determinant defining the index form descends to $R/\Z1$, and on integral coordinates it takes a value in $\{1,-1\}$ precisely at the classes of algebra generators. Condition~\eqref{eq:condition} is independent of the integral basis, provided the same basis is used at every place.
\end{lemma}

\begin{proof}
The group $R$ is free of rank $n$, and $1$ is primitive since $R\cap\Q=\Z$, so it extends to a basis. Over any $\Z$-algebra $A$, replacing $b$ by $b+t$ multiplies the matrix of powers on the right by a unitriangular one. Hence the determinant is a polynomial on $R/\Z1$ homogeneous of degree $\sum_{i=1}^{n-1}i=\binom n2$. By Cayley--Hamilton the first $n$ powers span $\Z[b]$, so they form a basis of $R$ precisely when this determinant is $\pm1$.

If $T$ is the basis-change matrix between two bases beginning with $1$, its lower right block $U$ gives the coordinate change on $R/\Z1$, and $I_{\mathrm{new}}(w')=(\det T)^{-1}I_{\mathrm{old}}(Uw')$. Here $U$ is unimodular, so invertible over every $A_v$. Reversing the orientation therefore changes every local sign at once. This proves both invariances. The determinant and generation arguments also apply to nonmaximal orders with a basis beginning with $1$.
\end{proof}

\begin{lemma}\label{lem:wood}
Suppose $n\ge2$ and $f$ is irreducible over $\Q$. Let $F(T)=f(T,1)$, $a_0=f(1,0)$, and $K=\Q(\theta)$ where $F(\theta)=0$. Then $R_f$ is an order in $K$ with ordered integral basis
\begin{equation}\label{eq:wood-basis}
1,\ \zeta_1,\dots,\zeta_{n-1},\qquad \zeta_j=\sum_{i=0}^{j-1}a_i\theta^{j-i}.
\end{equation}
Its discriminant is the binary discriminant $\Delta(f)$. Write $m=n-2$, $M=\binom{n-1}2$ and $N=\binom n2$. In the orientation~\eqref{eq:wood-basis}, with $b=b_0+\sum_{r=0}^m w_r\zeta_{r+1}$, the signed index form extends to an integral polynomial of bidegree $(M,N)$ in the coefficients of $f$ and the coordinates $w$. For a factorization $f=\prod_{i=1}^nL_i$ into linear forms it equals
\begin{equation}\label{eq:index-product}
I_f(w)=\prod_{i<j}\Bigl\langle w,\prod_{k\ne i,j}L_k\Bigr\rangle,
\end{equation}
where $\langle w,\sum_{r=0}^m c_rX^{m-r}Y^r\rangle=\sum_{r=0}^m w_rc_r$. In particular,
\begin{equation}\label{eq:veronese}
I_f(x^m,x^{m-1}y,\dots,y^m)=f(x,y)^M.
\end{equation}
The determinant represents both signs over $\R$.
\end{lemma}

\begin{proof}
Since $Y$ does not divide $f$, we have $a_0\ne0$. On the charts $Y\ne0$ and $X\ne0$ use $T=X/Y$ and $T^{-1}=Y/X$. A section is a pair of representatives $P\in\Z[T]$, $Q\in\Z[T^{-1}]$, taken modulo $F(T)$ and $T^{-n}F(T)$ on the respective charts, with $P-Q=F(T)q$ for some $q\in\Z[T,T^{-1}]$ on the overlap. Subtracting from $P$ the nonnegative-exponent terms of $q$ times $F$, and adding to $Q$ those of exponent at most $-n$ times $F$, leaves the section unchanged. For an exponent $j-n$ with $1\le j\le n-1$, let $P_j$ be the part of $T^{j-n}F(T)$ of strictly positive degree and $Q_j=P_j-T^{j-n}F(T)$. These give sections. Subtracting their prescribed multiples leaves $P=Q\in\Z[T]\cap\Z[T^{-1}]=\Z$, so the sections span. Evaluating the first representative at $\theta$ maps them to $1$ and the $\zeta_j$ of~\eqref{eq:wood-basis}. They are independent, having triangular transition matrix to the powers of $\theta$ with diagonal $1,a_0,\dots,a_0$. This identifies the ring and basis. The ring is integral over $\Z$ by the characteristic polynomials of multiplication on its free lattice.

The discriminant of an order is the determinant of its trace pairing on an integral basis. If $r_1,\dots,r_n$ are the roots of $F$, the matrix evaluating the basis at the roots has determinant $a_0^{n-1}\prod_{i<j}(r_j-r_i)$, by triangularity and the Vandermonde determinant. The trace matrix is the transpose of this evaluation matrix times itself, so its determinant is $\Delta(f)=a_0^{2n-2}\prod_{i<j}(r_j-r_i)^2$. This extends to the usual discriminant polynomial of binary forms: on $\prod L_i$ it is the product of the squared $2\times2$ determinants of coefficient pairs. It is homogeneous of degree $2n-2$, and an invertible binary substitution $g$ multiplies it by $(\det g)^{n(n-1)}$. If $R\subset R'$ are orders, the trace matrix changes by congruence and the absolute determinant of the change of basis is $[R':R]$. Consequently $\Disc(R)=[R':R]^2\Disc(R')$, with the analogous formula for lattices over $\Z_p$. Thus a discriminant squarefree over $\Z$, or of valuation at most one at $p$, gives the corresponding maximality.

For $i<j$ put $Q_{ij}=f/((X-r_iY)(X-r_jY))$. Expanding in $Y/X$ shows that its coefficient of $X^{m-r}Y^r$ is
\[
\sum_{k=0}^r a_k\sum_{u=0}^{r-k}r_i^ur_j^{r-k-u}=\frac{\zeta_{r+1}(r_j)-\zeta_{r+1}(r_i)}{r_j-r_i},
\]
where $\zeta_{r+1}(T)$ denotes the polynomial in~\eqref{eq:wood-basis}. For the determinant of the powers of $b$, divide the Vandermonde determinant in the conjugates of $b$ by the evaluation determinant of the Wood basis, in the same row order. This gives $I_f(w)=a_0^{-(n-1)}\prod_{i<j}\langle w,Q_{ij}\rangle$. Writing $L_i=\lambda_i(X-r_iY)$ with $\prod_i\lambda_i=a_0$ gives $Q_{ij}=\lambda_i\lambda_j\prod_{k\ne i,j}L_k$, and the factors $\lambda_i\lambda_j$ cancel $a_0^{-(n-1)}$. This proves~\eqref{eq:index-product} on the locus of distinct roots and nonzero leading coefficient.

For integrality, use the monic factors $X-r_iY$ in the product. It is symmetric over $\Z[w]$, of degree at most $M$ in each $r_i$, since each root occurs in exactly $M$ complementary products. In lexicographic leading-monomial elimination for symmetric polynomials, the leading exponents satisfy $d_1\ge\dots\ge d_n$. Subtract the leading coefficient times $e_1^{d_1-d_2}\cdots e_{n-1}^{d_{n-1}-d_n}e_n^{d_n}$, where the $e_i$ are the elementary symmetric functions. This has the specified leading monomial, ordinary degree $d_1\le M$ in the $e_i$, and individual root degrees at most $M$. The procedure terminates because the remaining root monomials have bounded degrees and the leading monomial decreases. Multiply the result by $a_0^M$ to restore the omitted scalars, and substitute $e_i=(-1)^ia_i/a_0$. This gives an integral polynomial, homogeneous of degree $M$ in the coefficients and, by the product, of degree $N$ in $w$. By density of the locus above, the factor identity holds for all tuples of linear factors. Evaluating every pairing at the monomial vector gives~\eqref{eq:veronese}, as each $L_k$ is used $M$ times. All these identities commute with specialization, including over $\Z_p$.

Over $\R$, $K\otimes\R\simeq\R^{r_1}\times\C^{r_2}$ with $r_1+2r_2=n$. The determinant at $\theta$ is nonzero. Conjugating one complex factor if $r_2>0$, or else swapping two real factors, is an algebra automorphism of determinant $-1$; applied to the power columns it negates the index value. Multiplying the resulting inputs by $|I_f(\theta)|^{-1/N}$ gives both unit signs.
\end{proof}

\begin{lemma}\label{lem:primitive}
If $n\ge2$, then $\mathcal M_n(B)$ is exactly the set of irreducible integral binary $n$-ics in the box defining maximal orders in their degree-$n$ fields. All its members are primitive, that is, their coefficients have greatest common divisor one.
\end{lemma}

\begin{proof}
Let $f\in\mathcal M_n(B)$. The zero form is excluded, since the global functions on $\PP^1_\Z$ are $\Z$, by intersecting $\Z[T]$ and $\Z[T^{-1}]$ on the overlap. Localization is exact, so the equalizer of the two chart restrictions commutes with passage to $\Q$, and the global functions on the rational fibre form $K$. As $f\ne0$ and $\Q$ is infinite, a rational change of coordinates moves infinity off the zeros. The rational fibre is then contained in the finite chart, with ring $\Q[T]/(F(T))$ for a degree-$n$ dehomogenization $F$. This is a field, so $F$, and hence $f$, is irreducible over $\Q$.

Write $f=dg$ with content $d>0$ and $g$ primitive. Restriction gives a map $R_f\to R_g$, which is an isomorphism over $\Q$ and injective because $R_f$ is torsion-free. By Lemma~\ref{lem:wood}, $R_g$ is an order in the same field, hence integral over $\Z$; maximality of $R_f$ forces the map to be onto. If $d>1$, a section represented on the charts by $P\in\Z[T]$ and $Q\in\Z[T^{-1}]$ has $P-Q\in dg(T,1)\Z[T,T^{-1}]$. Modulo $d$ the two polynomials agree as Laurent polynomials, so both reduce to a common constant. Subtract a lift of that constant and divide both representatives by $d$; the resulting pair has difference divisible by $g(T,1)$ and defines a section of $R_g$. Thus the image of restriction lies in $\Z1+dR_g$, a proper subgroup of $R_g$ by~\eqref{eq:wood-basis} and $n\ge2$, a contradiction. Hence $d=1$. Conversely, for any rationally irreducible binary form of degree $n\ge2$, Lemma~\ref{lem:wood} gives a degree-$n$ fraction field; if its order is maximal, the form lies in the restricted family at the stated height.
\end{proof}

\section{Local solubility and the squarefree sieve}\label{sec:local}

The next two lemmas reduce us to finitely many primes. The first shows that for $p>P_n$ the condition $p^2\nmid\Delta(f)$ makes $f$ represent $1$ over $\Z_p$; the second counts the forms to which it applies, with conditions imposed at finitely many primes. Together they give a positive-proportion family with a common local sign.

\begin{lemma}\label{lem:large-p}
Let $n\ge3$ and put $P_n=n^4$. For a prime $p>P_n$, every homogeneous $f\in\Z_p[X,Y]$ of degree $n$ with $p^2\nmid\Delta(f)$ represents $1$ over $\Z_p$.
\end{lemma}

\begin{proof}
By homogeneity of the discriminant, $\bar f\ne0$. Since $p>n$, there is a residue $t$ with $\bar f(t,1)\ne0$. Taking a lift of $(t,1)$ and $(1,0)$ as columns yields $U\in\GL_2(\Z_p)$ such that the leading coefficient $a$ of $g=f\circ U$ is a unit. By Lemma~\ref{lem:wood}, the discriminant changes only by a unit. Set $G(T)=a^{-1}g(T,1)$. Multiplication by $G'$ on $\Z_p[T]/(G)$ has determinant $(-1)^N\Disc(G)$, where $N=\binom n2$: on the roots $r_i$ of $G$ it is diagonal with entries $G'(r_i)$. Its valuation is at most one. Modulo $p$ its kernel consists of the multiples of $\bar G/\gcd(\bar G,\bar G')$, and has dimension $r=\deg\gcd(\bar G,\bar G')$. Lifting a residue basis beginning with a kernel basis gives $r$ columns divisible by $p$, so $r\le1$. A root of multiplicity $e$ contributes $e-1$ to $r$, because $p>n$. Thus at most one root is double and the others are simple; in particular, a simple root exists over $\overline{\F}_p$.

By the Weil bound for multiplicative character sums~\cite[Theorem~5.41]{LN}, if $\chi$ has order $j>1$ and a monic polynomial $P$ is not a $j$-th power and has $s$ distinct roots over $\overline{\F}_p$, then $|\sum_{u\in\F_p}\chi(P(u))|\le(s-1)\sqrt p$, with $\chi(0)=0$. Here $\bar G$ is no such power, having a simple root, and multiplying by $\bar a$ changes a nontrivial character sum by a factor of modulus one. Write $d=\gcd(n,p-1)$ and choose a character $\psi$ of order $d$ of the cyclic group $\F_p^\times$. Extending all characters, the trivial one included, by zero at zero, the number of nonzero $z$ with $z^n=w$ is $\sum_{j=0}^{d-1}\psi^j(w)$; sum a geometric series on powers of a generator. In the sum over $w=\bar g(u,1)$, $u\in\F_p$, the trivial character contributes at least $p-n$. Hence the number of pairs $(u,z)$ with $z\ne0$ and $z^n=\bar g(u,1)$ is at least
\[
p-n-(d-1)(n-1)\sqrt p\ \ge\ p-n-(n-1)^2\sqrt p>0,
\]
because $\sqrt p>n^2$. Lift $u$ arbitrarily and apply simple-root Hensel to $Z^n-g(u,1)$ at $z$. The lifted root $Z$ is a unit, and $g(u/Z,1/Z)=1$ by homogeneity. Substituting by $U$ yields the desired input for $f$.
\end{proof}

\begin{lemma}\label{lem:sieve}
Fix $n\ge3$ and a bounded Jordan measurable set $U\subset\R^{n+1}$, that is, one whose boundary has Lebesgue measure zero. At the primes of a finite set $T$, impose prescribed residue sets modulo fixed positive powers of the primes. At every $p\notin T$ require $p^2\nmid\Delta(f)$, optionally together with $p^2\nmid a_0$. Then the number of integral vectors in $BU$ satisfying these conditions is
\[
B^{n+1}\vol(U)\prod_p\mu_p+o(B^{n+1}),
\]
where $\mu_p$ is the fraction of residue classes satisfying the condition at $p$. For $p\notin T$ these probabilities are positive and equal to $1-O_n(p^{-2})$.
\end{lemma}

\begin{proof}
For finitely many conditions, the Chinese remainder theorem gives the product of residue fractions, and Riemann sums on the residue lattices give the volume term. To pass to all primes, we bound the contribution of primes above $L$ in a full coefficient box $H<X$ containing $BU$, where $X\asymp_UB$. The number of bad classes modulo $p^2$ for the discriminant is $O_n(p^{2n})$ at odd primes, by~\cite[Proposition~A.1]{BSW}; the classes with $p^2\mid a_0$ satisfy the same bound. For $L<p\le\sqrt X$ each class has $O_n((X/p^2)^{n+1})$ vectors, so their union costs $O_n(X^{n+1}\sum_{p>L}p^{-2})$. If $a_0\ne0$, no prime $p>\sqrt X$ can have $p^2\mid a_0$, and $a_0=0$ costs $O_n(X^n)$.

For discriminants at $p>\sqrt X$, we use the strong and weak square-divisibility estimates of Bhargava, Shankar and Wang~\cite[Theorem~5(a)--(c)]{BSW}. Divisibility at $p$ is strong if $p^2\mid\Delta(f+pg)$ for every integral $g$, and weak otherwise. For squarefree $m>Y$ all of whose prime factors are of the indicated type, the respective unions are bounded by
\[
\begin{array}{ll}
\text{strong:} & O_{n,\epsilon}(X^{n+1+\epsilon}/Y+X^n),\\
\text{weak, odd } n: & O_{n,\epsilon}(X^{n+1+\epsilon}/Y+X^{n+1-1/(2n)+\epsilon}),\\
\text{weak, even } n: & O_n(X^{n+1+1/(88n^5)}/\sqrt Y+X^{n+1-1/(88n^6)}).
\end{array}
\]
Taking $m=p$ and the cutoff $Y=\sqrt X$ gives $o(X^{n+1})$ for sufficiently small fixed $\epsilon>0$. Thus the normalized tail count tends to zero as $B\to\infty$ and then $L\to\infty$. The probabilities away from $T$ are positive: a monic irreducible reduction has unit discriminant and leading coefficient, and finite fields have monic irreducibles of every degree, such as minimal polynomials of multiplicative generators of their extensions. The bound on bad residue classes gives $1-\mu_p=O_n(p^{-2})$. Hence the product converges, and is positive if the factors at the specified primes are; this proves the formula.
\end{proof}

\begin{lemma}\label{lem:common-sign}
For every fixed $n\ge3$, a positive lower proportion of all integral binary $n$-ic coefficient vectors give maximal orders of degree-$n$ fields with a common local index sign. In the Wood orientation the sign can be taken to be $+1$.
\end{lemma}

\begin{proof}
First, for every prime $p$ there is a monic irreducible polynomial of degree $n$ over $\F_p$ whose coefficient of $T^{n-1}$ is $-1$. The trace map on $\F_{p^n}$ is $u\mapsto\sum_{i=0}^{n-1}u^{p^i}$. It is $\F_p$-linear, takes values in $\F_p$ by Frobenius, and is nonzero since its polynomial has degree $p^{n-1}<p^n$, so its fibre over $1$ has cardinality $p^{n-1}$. The union of the shorter Frobenius orbits has size at most $\sum_{j=1}^{\lfloor n/2\rfloor}p^j<p^{\lfloor n/2\rfloor+1}\le p^{n-1}$, since such an orbit has length a proper divisor of $n$. For an element of full orbit in the trace-one fibre, the product of $T$ minus its conjugates is the required polynomial.

For each $p\le P_n$, prescribe $f\bmod p$ to be the homogenization of one such polynomial, with coefficient vector $v_p$. Then $a_0\equiv1$ and $a_1\equiv-1\bmod p$, and $\Delta(f)$ is a unit. The polynomial $f(1,Y)-1$ has a simple root modulo $p$ at zero, so $f$ represents $1$ over $\Z_p$, even at primes dividing $n$. A prescribed irreducible reduction with unit leading coefficient forces irreducibility over $\Q$: in any rational factorization one can take both factors with minimum coefficient valuation zero at $p$, extracting a scalar, which must be a unit since the reductions have nonzero product. Both reduced factors keep their degrees, as the leading coefficient is a unit, and would factor the prescribed irreducible reduction. At all remaining primes require $p^2\nmid\Delta(f)$. By Lemma~\ref{lem:sieve} the resulting density is
\[
\prod_{p\le P_n}p^{-(n+1)}\prod_{p>P_n}\Pr\bigl(p^2\nmid\Delta(f)\bigr)>0.
\]
The discriminant is squarefree, so the order is maximal. At every $p>P_n$ we apply Lemma~\ref{lem:large-p}. The identity~\eqref{eq:veronese} then gives the desired index value at every finite place, and Lemma~\ref{lem:wood} gives it over $\R$.
\end{proof}

In particular $M_n(B)\asymp_nB^{n+1}$, so a positive lower proportion in $\mathcal M_n(B)$ is equivalent to a lower bound of order $B^{n+1}$. We now turn to the global obstruction.

\section{Cubic orders}\label{sec:cubic}

For cubic fields the index form is itself a binary cubic presenting $\OO_K$ (Lemma~\ref{lem:cubic-form}), of height $O(D^{1/4})$ when $\OO_K/\Z1$ is not too skewed (Lemma~\ref{lem:cubic-height}). The fields of Alp\"oge, Bhargava and Shnidman, with the equidistribution of Bhargava and Harron, supply $\gg B^4$ such forms of height at most $B$.

\begin{lemma}\label{lem:cubic-form}
Let $K$ be any cubic field and $(1,\omega,\eta)$ any integral basis of $\OO_K$. Define $f$ by
\[
1\wedge\alpha\wedge\alpha^2=f(x,y)\,(1\wedge\omega\wedge\eta),\qquad \alpha=x\omega+y\eta.
\]
Then $f$ is an integral binary cubic, $f(1,0)\ne0$, and $R_f\simeq\OO_K$. If the signed index form of $\OO_K$ represents one fixed sign at every finite prime in some integral orientation, then in the displayed basis $f$ represents $1$ at every finite prime and over~$\R$.
\end{lemma}

\begin{proof}
The defining determinant is integral and homogeneous of degree three. Since $\omega\notin\Q$ has degree three, $1,\omega,\omega^2$ are independent. Translating $\alpha$ by a scalar changes $\alpha^2$ by a combination of $1,\alpha$, so $f$ is defined on the quotient by $\Z1$. A change of integral basis there acts by an invertible integral substitution, and changing the generator of the top exterior power changes the sign of $f$. These are bijective over every $\Z_p$, and $f(-x,-y)=-f(x,y)$, so under the hypothesis both signs occur at each finite prime. Over $\R$ take $x=\sqrt[3]{1/f(1,0)}$, $y=0$.

We verify $R_f\simeq\OO_K$ directly. If $\omega\eta=r+s\omega+t\eta$, replace $\omega,\eta$ by $\omega-t,\eta-s$; their product becomes $r+st$. These translations preserve $f$ and the orientation. Now write
\[
\omega\eta=h,\qquad \omega^2=m-b\omega+a\eta,\qquad \eta^2=k-d\omega+c\eta
\]
with integer coefficients. On the quotient the determinant is
\[
x(ax^2+cy^2)-y(-bx^2-dy^2)=ax^3+bx^2y+cxy^2+dy^3=f(x,y).
\]
Comparing coefficients in $h\omega=(\omega^2)\eta=(ak-bh)-ad\omega+(m+ac)\eta$ gives $h=-ad$ and $m=-ac$. Hence, with $\theta=\omega/a$ and $a=f(1,0)\ne0$,
\[
\omega=a\theta,\qquad \eta=a\theta^2+b\theta+c,\qquad F(\theta)=0,\qquad F(T)=f(T,1),
\]
where the last identity follows from $\omega\eta=-ad$.

On the charts $y\ne0$ and $x\ne0$ put $T=x/y$, $S=y/x$, and $J(S)=f(1,S)$. A global section is a pair of classes $U(T)\in\Z[T]/(F)$ and $V(S)\in\Z[S]/(J)$ agreeing on the overlap; as $J(T^{-1})=T^{-3}F(T)$, this means
\[
U(T)-V(T^{-1})=F(T)q(T),\qquad q\in\Z[T,T^{-1}].
\]
Terms of $q$ of exponent $\ge0$ are removed by changing $U$ by a multiple of $F$, and those of exponent $\le-3$ by changing $V$ by a multiple of $J$. For the remaining exponents $-2$ and $-1$, the pairs
\[
(aT,\,-b-cS-dS^2),\qquad (aT^2+bT+c,\,-dS)
\]
have differences $T^{-2}F(T)$ and $T^{-1}F(T)$ respectively. Subtracting integer multiples of these sections leaves equal Laurent polynomials in $T$ and $T^{-1}$, hence in $\Z[T]\cap\Z[T^{-1}]=\Z$. So these two sections and $(1,1)$ span $R_f$. The ring homomorphism evaluating the first component at $\theta$ sends $(1,1)$ and the two sections to $1,\omega,\eta$, an integral basis; so it is injective with image $\OO_K$.
\end{proof}

\begin{lemma}\label{lem:cubic-height}
Let $K$ be a cubic field of signature $(1,1)$ and $D=|\Disc K|$. On $E=K\otimes\R=\R\times\C$ use the Euclidean norm $\|(r,z)\|^2=r^2+2|z|^2$. Let $P$ be orthogonal projection onto $1^\perp$, let $L=P(\OO_K)$, and let $A$ be its area covolume. If the shortest nonzero vector of $L$ has length at least $\delta\sqrt A$ for some $\delta>0$, then there is an integral basis starting with $1$ whose signed index form satisfies
\[
H(f)\le C_\delta D^{1/4},
\]
where $C_\delta$ depends only on $\delta$.
\end{lemma}

\begin{proof}
The embedding matrix of an integral basis, with rows indexed by the three embeddings, has squared determinant equal to the discriminant, by the trace pairing. Replacing the two complex rows by $\sqrt2$ times the real and imaginary parts of the first is a row operation of determinant $\pm1$, giving orthonormal coordinates for the norm, so $\OO_K$ has covolume $\sqrt D$. Projecting a basis starting with $1$ gives a basis of $L$, so $P$ identifies $\OO_K/\Z1$ with $L$, and
\[
A=\sqrt D/\|1\|=\sqrt{D/3}.
\]

Let $u$ be a shortest nonzero vector of $L$ and $s=\|u\|$. Its coordinates in a lattice basis are coprime, as $u$ is shortest. By B\'ezout extend it to a basis $u,v$, and subtract from $v$ a nearest integer multiple of $u$, so that the component of $v$ along $u$ has length at most $s/2$. The perpendicular component has length $A/s$. Therefore
\[
s^2\le\|v\|^2\le s^2/4+A^2/s^2,\qquad s^2\le 2A/\sqrt3.
\]
Since $s\ge\delta\sqrt A$, both lengths are at most $M_\delta\sqrt A$, where $M_\delta=(1/(2\sqrt3)+\delta^{-2})^{1/2}$.

Lift $u,v$ to $\omega,\eta\in\OO_K$, completing $1$ to a basis. For $\alpha=x\omega+y\eta$ let $w=P\alpha=xu+yv$. Writing $\alpha=w+t1$ gives $P(\alpha^2)=P(w^2)+2tw$. Taking the first axis along $1$ and projecting the wedge formula of Lemma~\ref{lem:cubic-form} onto the plane gives, for any oriented area determinant there,
\[
f(x,y)=\frac{\det(w,P(w^2))}{\det(u,v)}.
\]
In the algebra $E$, $\|zz'\|\le\|z\|\|z'\|$, since each coordinate of $z$ has modulus at most $\|z\|$. Hence $T(r,s',t')=\det(r,P(s't'))$ on planar vectors is trilinear and bounded by $\|r\|\|s'\|\|t'\|$. In $T(w,w,w)$ the coefficient of $x^{3-j}y^j$ is a sum of $\binom3j$ terms with $j$ copies of $v$ and $3-j$ of $u$. Since $|\det(u,v)|=A$,
\[
H(f)\le3(M_\delta\sqrt A)^3/A=3^{3/4}M_\delta^3D^{1/4}.
\]
No restriction on the scalar parts of the lifts was needed.
\end{proof}

\begin{lemma}\label{lem:cubic-fields}
There exist $\delta,c_0>0$ such that, for all sufficiently large $X$, at least $c_0X$ cubic fields of signature $(1,1)$ and absolute discriminant less than $X$ satisfy both~\eqref{eq:condition} for their index forms and the lattice bound of Lemma~\ref{lem:cubic-height}.
\end{lemma}

\begin{proof}
Let $N(X)$ count, up to isomorphism, the cubic fields of this signature with absolute discriminant less than $X$. By the Davenport--Heilbronn theorem~\cite[Theorem~1]{BST},
\[
N(X)\sim X/(4\zeta(3)).
\]
By~\cite[Theorem~1 and Definitions~2--3]{ABS3} for negative discriminants, at least $a_0N(X)$ of these fields satisfy~\eqref{eq:condition}, for some $a_0>0$ and all sufficiently large $X$. The condition at infinity is automatic.

For a planar lattice $L$ of covolume $A$, let $\lambda(L)$ be the length of its shortest nonzero vector divided by $\sqrt A$. It is positive and continuous on the space of shapes, since near any basis only finitely many integral combinations can be shortest. Let $\mu$ be the invariant probability measure on this space. As at most countably many level sets of $\lambda$ have positive measure, we may choose $\delta>0$ so small that
\[
\mu(\lambda<\delta)<a_0/4,\qquad \mu(\lambda=\delta)=0.
\]
Every such field has Galois group $S_3$, since complex conjugation acts as a transposition. So the equidistribution theorem of Bhargava and Harron~\cite[Theorem~1 and~(3)]{BH} applies to the lattices $L$ of Lemma~\ref{lem:cubic-height}: for large $X$ fewer than $(a_0/2)N(X)$ of \emph{all} these fields have $\lambda<\delta$. Discarding them leaves at least $(a_0/2)N(X)$ fields satisfying both requirements.
\end{proof}

\begin{proposition}\label{prop:cubic}
We have $G_3(B)\gg B^4$.
\end{proposition}

\begin{proof}
Take $X=(B/C_\delta)^4$ in Lemma~\ref{lem:cubic-fields}. For each resulting field Lemma~\ref{lem:cubic-height} gives an index form of height at most $B$. By Lemma~\ref{lem:cubic-form} this form presents the ring of integers and represents $1$ everywhere locally. Distinct fields give distinct forms, as the field is the fraction field of the ring. This gives at least $c_0C_\delta^{-4}B^4$ forms.
\end{proof}

\section{Quartic orders}\label{sec:quartic}

We bound the monogenic quartics with cubic resolvent $h$ by the nontrivial classes in a group $V_h$ of square classes, then amplify each class into $2^k$ auxiliary quartic orbits, counted by Bhargava and Shankar. Both steps compare lattices in one rational quadratic space: at each of $k$ selected primes the lattice of the original quartic is stable under the maximal cubic order, while the auxiliary lattices are free of rank one over a suborder of index $p$, in two ways. For large $k$ the monogenic proportion is small.

\subsection{The pencil and the full index form}\label{sec:quartic-pencil}

We express the index form and resolvent of a quartic through its pencil of ternary quadratics.

\begin{lemma}\label{lem:pencil}
Write $F=aX^4+bX^3Y+cX^2Y^2+dXY^3+eY^4$. Let $A,B_F$ be the symmetric matrices of
\[
A[r]=uw-v^2,\qquad B_F[r]=au^2+buv+cv^2+dvw+ew^2,\qquad r=(u,v,w)^t.
\]
Put $T_0=A^{-1}B_F$, $T=T_0+(c/3)1$. Then
\[
\det(Z-T)=h(Z)=Z^3-(I/3)Z-J/27,\qquad \operatorname{disc}(h)=\Delta(F),
\]
where $I=c^2-3bd+12ae$, $J=72ace+9bcd-27ad^2-27b^2e-2c^3$. For irreducible $F$, in the orientation of the basis $1,a\xi,a\xi^2+b\xi,a\xi^3+b\xi^2+c\xi$ with $F(\xi,1)=0$, the index form is
\begin{equation}\label{eq:quartic-index}
\mathcal I_F(r)=\det\bigl(B_F[r]1-A[r]T_0\bigr).
\end{equation}
In particular $\mathcal I_F(x^2,xy,y^2)=F(x,y)^3$.
\end{lemma}

\begin{proof}
The based ring and its discriminant are as in Lemma~\ref{lem:wood}, and $a\ne0$ by irreducibility. Directly,
\[
T_0=\begin{pmatrix}0&d&2e\\-b/2&-c&-d/2\\2a&b&0\end{pmatrix},\qquad
\det(Z-T_0)=Z^3+cZ^2+(bd-4ae)Z+ad^2+b^2e-4ace,
\]
and shifting gives $h$. For roots $x_1,\dots,x_4$, the eigenvalues of $T_0$ are $\lambda_{ij|kl}=-a(x_ix_j+x_kx_l)$ for the three pairings: expanding in elementary symmetric functions gives the displayed cubic; alternatively, the products below exhibit the three singular members of the pencil. Their differences are, up to sign, $a(x_i-x_j)(x_k-x_l)$, which proves the discriminant identity (and $\Delta=(4I^3-J^2)/27$). These polynomial identities extend by density to all quartics, including $a=0$.

For the element with coordinates $r$ after the initial $1$, the conjugate difference at $i,j$ over $x_i-x_j$ is $a(u-(x_k+x_l)v+x_kx_lw)$, by the first two elementary symmetric functions. Multiplying the two complementary linear factors \emph{without} the $a$'s gives $(B_F[r]-\lambda_{ij|kl}A[r])/a$: the coefficients of $uw$ and $v^2$ are $-\lambda/a$ and $(c+\lambda)/a$. The conjugate basis has determinant $a^3$ times the Vandermonde. So the ratio of the two Vandermondes, with this factor removed, is the product of the three $B_F[r]-\lambda A[r]$, proving~\eqref{eq:quartic-index}; this fixes the signs with no convention for a cubic index form.
\end{proof}

We also use the following pencil facts. Over a field of characteristic not $2,3$, the substitution $r=(X^2,XY,Y^2)^t$ maps ternary quadratics onto binary quartics with kernel spanned by $A$ (compare the six monomials). So \emph{any} symmetric $B$ giving $F$ has trace-free operator $A^{-1}B-\Tr(A^{-1}B)1/3=T$. For $g\in\GL_2$ let $S_g$ be the map on these triples induced by $g$, divided by $\det g$. It preserves $A$, the determinant of the symmetric $2\times2$ matrix with entries $u,v,w$. So for $\det g=\pm1$ substitution on quartics acts by isometry and conjugation on the trace-free pair. The same holds over~$\Q$.

\subsection{Local conditions on the quartic}\label{sec:quartic-local}

We define the family $\mathcal F(B)$; its reductions $\alpha Q^2$ at $k$ selected primes control the splitting of $h$.

Fix a compact box $\Omega\subset(-1,1)^5$ of positive volume with $\Delta<0$ on it, for example a small box around a small positive multiple of $X^4-Y^4$. Choose a finite nonempty set $S$ of $k$ primes $p>25$ with $p\equiv1\pmod4$, and a distinguished $p_*\in S$. They may be arbitrarily large and numerous: any odd prime divisor of $(2\prod_{p\in S}p)^2+1$ is $1\bmod4$ and new. At $p\in S$ impose
\begin{equation}\label{eq:quartic-p}
\begin{gathered}
\bar F=\alpha Q^2,\qquad \alpha\in\F_p^\times,\quad Q\text{ a nonsingular binary quadratic},\\
v_p(\Delta)=2,\qquad \Delta/p^2\text{ a square unit}.
\end{gathered}
\end{equation}
At $p_*$ require also $\alpha$ nonsquare; its square class is intrinsic. Elsewhere impose
\begin{equation}\label{eq:quartic-small}
F\equiv X^4-XY^3+Y^4\pmod{p^3}\quad(p\le25),\qquad p^2\nmid\Delta\quad(p>25,\ p\notin S).
\end{equation}
Let $\mathcal F(B)$ be the set of quartics in $B\Omega$ satisfying these conditions. Then $3\mid c$, and $h$ is integral (shift the integral characteristic polynomial by $c/3$).

\begin{lemma}\label{lem:quartic-local}
At $p\in S$ the density of~\eqref{eq:quartic-p}, before the extra character restriction, is at least
\[
d_p=\frac{(1-1/p)^3}{2p^2}.
\]
The extra restriction halves this density. At such $p$ the quartic order is maximal, and $h$ splits over $\Q_p$ with two roots congruent modulo $p$ but not $p^2$ and the third distinct modulo~$p$. Ordering components accordingly, the cubic order $C_p=\Z_p[Z]/h$ is
\begin{equation}\label{eq:cubic-order-p}
\{(z_1,z_2,z_3)\in\Z_p^3:z_1\equiv z_2\pmod p\}.
\end{equation}
The integral matrix $T$ acting on $\Z_p^3$ admits a basis of eigenvectors over~$\Z_p$.
\end{lemma}

\begin{proof}
There are $p^2$ projective nonsingular quadratics: the singular ones are $p+1$ of the $p^2+p+1$. Each has $p-1$ distinct multiples of its square. For the lifts, make an invertible integral $p$-adic substitution giving a unit leading coefficient (there are at most two distinct roots). It multiplies the discriminant by the twelfth power of a unit, by the root-difference formula, preserving its square class. Divide by the leading unit. 
Over the unramified splitting extension of $\Q_p$, Hensel's lemma factors the monic quartic into two monic quadratics reducing to $(X-r_i)^2$, $r_1\ne r_2$, with unit resultant. In coordinates $X-\tilde r_i$, for lifts $\tilde r_i$ of the roots, their linear and constant coefficients are divisible by $p$, and the discriminant of each divided by $p$ reduces to $-4$ times its constant coefficient divided by $p$. These residues are the values of the quartic at $\tilde r_i$ divided by $p$ and by the unit value of the other factor. As the lift varies they are uniform in $\F_p^2$ in the split case, and conjugate uniform elements of $\F_{p^2}$ otherwise: evaluating linear polynomials already surjects onto the quadratic residue algebra, also after normalizing the leading unit. Their product is nonzero with probability $(1-1/p)^2$ in the split case and $1-1/p^2$ in the nonsplit case. In each case half of them give a square discriminant quotient, by uniformity of the norm and the fixed unit factors. The projective quadratics split in $p(p+1)/2$ cases and not in $p(p-1)/2$, and
\[
\frac{p+1}{2p}(1-1/p)^2+\frac{p-1}{2p}(1-1/p^2)=(1-1/p)(1-1/p^2).
\]
So the exact density is $\frac1{2p^2}(1-1/p)^2(1-1/p^2)$, in particular at least $d_p$. The scalar character is independent of this.

Each lifted quadratic has discriminant of valuation one, so its roots differ by valuation $1/2$; hence the quartic algebra is ramified, as an unramified one would split over an unramified extension. The field discriminant is thus divisible by $p$~\cite[Ch.~I, Section~8]{Neukirch}, and since $v_p(\Delta)=2$ the square-index relation forces maximality. The coordinate change does not alter the splitting field.

Write $Q(X,Y)=L(X^2,XY,Y^2)$ with $L$ linear. Modulo $p$, $B_F=\lambda A+\alpha L^tL$ and $D=LA^{-1}L^t=4L_1L_3-L_2^2\ne0$. So $T_0$ has a semisimple double eigenvalue $\lambda$ and a simple one $\lambda+\alpha D$. The simple root lifts, and by the unit resultant the remaining quadratic has discriminant of valuation two with square unit part, proving the splitting and distances. The evaluation lattice of $1,Z,Z^2$ has determinant of valuation one by Vandermonde, proving~\eqref{eq:cubic-order-p}. On the lattice of the pencil the projector $(T-z_1)(T-z_2)/((z_3-z_1)(z_3-z_2))$ to the simple branch is integral, where $z_i$ are the roots of $h$. On the complementary summand $T-z_1$ vanishes modulo $p$ by semisimplicity, so $(T-z_1)/(z_2-z_1)$ is another integral projector. This gives the eigenbasis.
\end{proof}

\begin{lemma}\label{lem:quartic-family}
Every $F\in\mathcal F(B)$ is irreducible with maximal quartic order. Its resolvent $h$ is irreducible of signature $(1,1)$, and $\mathcal I_F$ represents $1$ everywhere locally. Moreover,
\[
\liminf_{B\to\infty}B^{-5}|\mathcal F(B)|\ge c_0\prod_{p\in S}d_p,
\]
where $c_0>0$ is independent of~$S$.
\end{lemma}

\begin{proof}
Modulo two the model $X^4+X+1$ has no root and is not $(X^2+X+1)^2$, so it is irreducible. Its discriminant is $256-27=229$, a unit at the small primes, and $h$ reduces modulo three to $Z^3-Z+1$, which has no root. The negative discriminant gives the signature. Maximality follows from Lemma~\ref{lem:quartic-local} and the square-index relation.

At the small primes $a$ is a unit square (at two since $a\equiv1\bmod8$). For $p>25$ outside $S$, the reduction is neither zero nor a geometric scalar square: after moving a nonroot to infinity, a square has a gcd of degree at least two with its derivative, so the resultant matrix has corank at least two modulo $p$, forcing $p^2\mid\Delta$. A zero reduction is excluded by homogeneity. So the normalized double cover $z^2=\bar F$ of $\PP^1$ is geometrically connected of genus at most one, by Riemann--Hurwitz in degree two: after removing square factors there are two or four branch points of odd multiplicity. By Hasse--Weil~\cite{Weil-courbes} it has at least $p+1-2g\sqrt p>8$ points over $\F_p$, at most eight over the roots, so there is a nonzero square value, which lifts by Hensel to a unit square. Over $\R$, $\Delta<0$ gives two simple real roots, hence a positive value. In all cases a value $F(x,y)=z^2$ with $z$ invertible makes~\eqref{eq:quartic-index} equal to $1$ at $(x^2,xy,y^2)/z$, by homogeneity of degree six.

At $p\in S$ put $s=B_F[r]$, $t=A[r]$ and $m=s-\lambda t$, so $m\equiv\alpha L(r)^2\pmod p$. Then~\eqref{eq:quartic-index} is $m^2(m-\alpha Dt)$. On $L(r)=1$ any $t$ occurs: translate $A^{-1}L^t/D$ by $\ker L$, on which $A$ is a nonsingular binary quadratic. A diagonal nonsingular binary quadratic represents all of $\F_p$, since two translated scaled sets of squares, each of size $(p+1)/2$, meet. Choose $t$ with $m-\alpha Dt=m^{-2}$. The index value is then $1\bmod p$, and scaling by a unit lifts it to $1$, as sixth powers cover $1+p\Z_p$ by Hensel. This works for either square class of~$\alpha$.

For the count apply Lemma~\ref{lem:sieve} with the small primes and $S$ as exceptional set, with the specified residue sets modulo $p^3$ (all conditions at $S$ are determined modulo $p^3$). The factors at $p>25$ outside $S$ are positive and $1-O(p^{-2})$, and omitting any of them increases the product over $p>25$. The volume, the small-prime densities and the factor $1/2$ at $p_*$ give the uniform lower bound $c_0\prod_{p\in S}d_p$.
\end{proof}

\subsection{Monogenic quartics with a given resolvent}\label{sec:quartic-mono}

A generator gives a nontrivial class in $V_h$, and forms with resolvent $h$ are determined, up to bounded multiplicity, by square classes $[d_F]$ with ratios in~$V_h$.

Fix a resolvent $h$ occurring in $\mathcal F(B)$ and write $E=\Q[\theta]=\Q[Z]/h$, $C=\Z[\theta]$ and $\OO=\OO_E$. Write $E_p=E\otimes_\Q\Q_p$, with completed lattices $C_p$ and $\OO_p$. Outside $S$, $C_p=\OO_p$ by the discriminant-index formula; at $S$ we order components as in~\eqref{eq:cubic-order-p}. Define the group of square classes
\begin{equation}\label{eq:Vh}
V_h=\left\{[x]\in E^\times/E^{\times2}:
\begin{array}{l}
\Nm_{E/\Q}(x)\in\Q^{\times2},\\
v_{\mathfrak p}(x)\equiv0\pmod2\text{ at each finite prime of }E,\\
x_3\in\Q_p^{\times2}\text{ for each }p\in S
\end{array}\right\}.
\end{equation}
Here $v_{\mathfrak p}$ is the normalized discrete valuation and $x_3$ the component on the simple branch at~$p$. These conditions depend only on the square class and define a subgroup. Finiteness follows from the orbit construction below; until then, bounds by $|V_h|$ lie in $[0,\infty]$.

\begin{lemma}\label{lem:quartic-mono}
If a form in $\mathcal F(B)$ with resolvent $h$ is monogenic, then $V_h$ has a nonidentity class. Moreover, among monogenic forms in the family the vector $([\alpha_p])_{p\in S}$ of scalar characters takes at most four values.
\end{lemma}

\begin{proof}
For a generator, \eqref{eq:quartic-index} with $s=B_F[r]$, $t=A[r]$ gives
\[
y=s-t(\theta-c/3)\in C,\qquad \Nm(y)=\varepsilon=\pm1.
\]
So $x=\varepsilon y$ is a norm-one unit of $C$ (its integral multiplication matrix is unimodular). At $p\in S$ the first two residues of $y$ coincide and equal $\alpha_pL(r)^2$, by the proof of Lemma~\ref{lem:quartic-family}; they are nonzero since $y$ is a unit. The sign $\varepsilon$ is a square there, and the third component of $x$ is a square, since its reduction is the inverse square of the common first residue and $p$ is odd. Hence $[x]\in V_h$, nontrivial because of $p_*$. The first-component characters of $x$ recover the prescribed vector.

There are at most four classes in $\OO^\times/\OO^{\times2}$. Indeed, the log absolute value at the real embedding has discrete image on $\OO^\times$: in a bounded log interval the other two conjugates are bounded too, by the unit norm, leaving finitely many integral characteristic polynomials. Its kernel is $\pm1$, and a discrete subgroup of $\R$ is cyclic or zero.
\end{proof}

For $d\in E^\times$ let $b_d(x,y)=\ell(dxy)$, where $\ell$ is minus the coefficient of $\theta^2$ in the power basis. The matrix of $b_1$ on $C$ has entries $0$ for $i+j<2$ and $-1$ for $i+j=2$ ($0\le i,j\le2$), so determinant $1$; thus $C$ is $b_1$-self-dual and $\det b_d=\Nm(d)$ in that basis. Every nondegenerate symmetric rational pairing $b$ making multiplication by $\theta$ self-adjoint has this form: self-adjointness of the powers of $\theta$ gives $b(x,y)=b(xy,1)$, nondegeneracy of $b_1$ identifies every functional with $\ell(d\,\cdot)$, and $d\ne0$ by nondegeneracy. For a separable split cubic with roots $z_i$, Lagrange interpolation gives
\begin{equation}\label{eq:lagrange}
b_d(x,y)=-\sum_{i=1}^3d_ix_iy_i/h'(z_i).
\end{equation}

\begin{lemma}\label{lem:quartic-dF}
Each $F\in\mathcal F(B)$ with resolvent $h$ has an associated class $[d_F]\in E^\times/E^{\times2}$ of square norm. For two forms with the same $h$ and the same scalar character vector, the ratio of their classes has even valuations at all odd primes and is a square on the simple branch at every $p\in S$. For fixed $h$ and $[d_F]$, the number of such forms in $B\Omega$ is bounded by a constant depending only on~$\Omega$.
\end{lemma}

\begin{proof}
Via $\theta\mapsto T$ the rational space of the pencil is an $E$-line, as $h$ is irreducible and the space has dimension three; identify it with $E$. As $T$ is self-adjoint, $A$ is then $b_{d_F}$. Changing the identification multiplies $d_F$ by a square; $\det A=1/4$ gives square norm. Let $M$ be the image of $\Z^3$. At odd $p$, $M_p$ is stable under $\OO_p$ (outside $S$ by integrality of $T$ and $\OO_p=C_p$, at $S$ by the integral projectors of Lemma~\ref{lem:quartic-local}), and self-dual since $A$ is unimodular. An $\OO_p$-lattice in $E_p$ is a product of fractional ideals of discrete valuation rings, so $M_p=m\OO_p$. For a fixed pairing $b_d$, self-duality determines $M_p$ uniquely: if $\OO_p^\vee$ is the $b_1$-dual, then
\[
dm^2\OO_p=\OO_p^\vee.
\]
Comparing two values of $d$ gives the parity assertion.

At $p\in S$ take a primitive basis vector $v_3$ of the simple summand; $A[v_3]$ is a unit by orthogonality and unimodularity. Reducing $B_F-\lambda A=\alpha_pL^tL$ on it gives
\[
(z_3-c/3-\lambda)A[v_3]\equiv\alpha_pL(v_3)^2\pmod p.
\]
The factor in parentheses is $z_3-z_1\not\equiv0$, fixed by $h$, so $L(v_3)\ne0$, and two forms with equal scalar character give the same square class of $A[v_3]$ in $\Q_p^\times$. Cancelling $-1/h'(z_3)$ in~\eqref{eq:lagrange} gives the simple-branch assertion.

To bound multiplicities, fix $d$ and identifications giving exactly $b_d$ for every form in the class; the lattice is unique at odd primes. At $2$ put $N=\OO_2M_2$. Since $\OO_2=C_2$ and $2T$ is integral, the basis $1,\theta,\theta^2$ gives $M_2\subset N\subset\frac14M_2$. Write $N=m\OO_2$. The $b_d$-dual satisfies $2M_2\subset M_2^\vee\subset M_2$ by the shape of $A$ (the dual has even outer coordinates). Thus
\[
32N\subset8M_2\subset4M_2^\vee\subset N^\vee\subset M_2^\vee\subset N.
\]
But $N^\vee=d^{-1}m^{-1}\OO_2$, since $C_2$ is $b_1$-self-dual. Hence the ideal exponents of $dm^2\OO_2$ lie between those of $2^{-5}\OO_2$ and $\OO_2$, giving boundedly many choices independently of $d,E$ (at most three factors, ramification indices at most three). For each, $4N\subset M_2\subset N$ leaves boundedly many subgroups of $(\Z/4)^3$. A rational lattice is determined by its localizations, since membership is integrality of the basis coordinates everywhere. So there are absolutely boundedly many global lattices.

For one lattice, the bases differ by an integral isometry of $A$ intertwining the operators, which is $\pm S_g$ for some $g\in\GL_2(\Z)$. On the conic $A=0$ the parametrization by $(X^2,XY,Y^2)$ identifies the projective action with an automorphism of $\PP^1$ over $\Q$, hence a linear fractional map (the degrees of mutually inverse rational functions multiply to one). Projective transformations agreeing on the conic agree everywhere, as four conic points form a projective frame. As $S_g$ is an isometry agreeing projectively with the given one, preservation of $A$ forces their ratio to be $\pm1$. Scale $g$ to be primitive integral. Integrality of $S_g$ implies that $\det g$ divides the squares of the four entries of $g$, so it is a unit. By the pencil facts, the quartics are then equivalent by integral substitution, since multiples of $A$ vanish on the conic.

Finally, each orbit meets $B\Omega$ in boundedly many vectors. Ordered triples of distinct projective roots of forms in $\Omega$ form a compact subset of the space of distinct triples, as compactness and $\Delta\ne0$ separate roots in the spherical metric. A projective map between triples is unique and continuous in both (map each to $0,1,\infty$). So the maps lie in a compact subset of $\PGL_2(\C)$, and representing matrices of determinant $\pm1$ are bounded: locally choose a continuous representative and normalize its determinant, with finitely many scalar choices. So boundedly many integral matrices occur.
\end{proof}

\begin{corollary}\label{cor:quartic-mono}
For each resolvent $h$, the number of monogenic forms in the family is at most $C_1(|V_h|-1)$, with $C_1$ independent of $S$, $B$ and~$h$.
\end{corollary}

\begin{proof}
Partition by the at most four scalar vectors of Lemma~\ref{lem:quartic-mono} and the at most eight parity vectors of the valuations of $d_F$ above two. In each part, dividing by one fixed class maps the classes $[d_F]$ injectively into $V_h$ by Lemma~\ref{lem:quartic-dF}, each carrying boundedly many forms. If the count is nonzero, Lemma~\ref{lem:quartic-mono} gives $|V_h|\ge2$, hence $|V_h|\le2(|V_h|-1)$.
\end{proof}

\subsection{Auxiliary quartics attached to a square class}\label{sec:quartic-aux}

Reversing Lemma~\ref{lem:quartic-dF}, each nonidentity class of $V_h$ yields unimodular lattices, hence $2^k$ quartic orbits.

\begin{lemma}\label{lem:ternary}
An integral unimodular symmetric bilinear lattice of signature $(1,2)$ has a basis with Gram matrix $D_0=\diag(1,-1,-1)$.
\end{lemma}

\begin{proof}
In rank $2$ or $3$ with absolute determinant one, diagonalize over $\R$ and take absolute eigenvalues to get a positive form of determinant one dominating the absolute value of the original form. Its open ellipsoid of squared radius $2$ has volume $2\pi>4$ or $4\pi2^{3/2}/3>8$ respectively. Half of it has volume greater than one, so two of its points differ by a nonzero lattice vector (integrate the translated indicator over a fundamental cell). Its original norm has absolute value less than two, so once made primitive it has norm $0$ or $\pm1$. A norm $\pm1$ vector splits off orthogonally over $\Z$; repeat in the complement as necessary. A primitive null vector $e$ pairs to one with some $f$ by unimodularity, and they split off a unimodular plane. Replacing $f$ by $f+je$ makes its norm zero or one; in the second case it splits off a unit vector. In the first case, by signature, the hyperbolic plane has an orthogonal line of norm $-1$, generated by $g$ say (also if the plane was the rank-two remainder). Then $e+f+g$, $e+g$, $f+g$ have Gram matrix $D_0$, and form a basis by the determinant.
\end{proof}

\begin{lemma}\label{lem:aux-quartics}
For every resolvent $h$ and every $[d]\ne1$ in $V_h$ there exist at least $2^k$ distinct $\GL_2(\Z)$-orbits of irreducible integral binary quartics $G$, disjoint also between different pairs $h,[d]$, with
\begin{equation}\label{eq:aux-invariants}
I(G)=16I(F),\qquad J(G)=64J(F)
\end{equation}
for any $F\in\mathcal F(B)$ with resolvent $h$. At each $p\in S$, $\bar G$ has geometrically exactly one double root and two simple roots, and $v_p(\Delta(G))=2$ with square unit quotient.
\end{lemma}

\begin{proof}
Fix a representative $d$ of the class. We construct lattices in $(E,b_d)$ stable under $\theta$ and self-dual for $b_d$. For $p\notin S$ the even valuations in~\eqref{eq:Vh} give $m_p\in E_p^\times$ with $dm_p^2\in\OO_p^\times$, and we use $m_pC_p=m_p\OO_p$, with $m_p=1$ at almost all $p$. At $p\in S$ first make $dm_p^2$ a unit in the three components. Its first two residues have the same square class, as its norm and third component are squares. Adjust one coordinate of $m_p$ by a unit so that these residues coincide. Then $dm_p^2\in C_p^\times$ by~\eqref{eq:cubic-order-p}, and there are two choices of lattice,
\[
m_pC_p,\qquad m_p(-1,1,1)C_p.
\]
They differ since $(-1,1,1)\notin C_p$, and have the same squared multiplier. All are self-dual, as $C_p$ is $b_1$-self-dual and the adjusted factor is a $C_p$-unit, and each is $\theta$-stable and free of rank one over~$C_p$.

These choices patch to $2^k$ distinct global lattices $M$, of rational vectors in all the local lattices. For some integer $N>0$ the local lattices lie between $NC_p$ and $N^{-1}C_p$ at every prime, and the specified subgroups patch by the Chinese remainder theorem in $N^{-1}C/NC$. By local self-duality the pairing is integral unimodular. Its real signature is $(1,2)$: the two factors of $E\otimes\R$ are orthogonal as their product vanishes, the complex one carries a form of type $(1,1)$, which changes sign under multiplication by $i$, and the determinant $\Nm_{E/\Q}(d)$ in the power basis is positive.

Lemma~\ref{lem:ternary} gives isometric basis maps $U:\Z^3\to M$ from $D_0$. Let
\[
P(u,v,w)^t=((u+w)/2,(u-w)/2,v)^t,\qquad W=UP.
\]
Then $W^tb_dW=A$. With $r=(X^2,XY,Y^2)^t$ set
\[
G(X,Y)=4b_d(\theta Wr,Wr).
\]
It is integral as $2P$ is integral and $\theta M\subseteq M$. Its trace-free operator is $4W^{-1}\theta W$ (writing $\theta$ for multiplication), as $\Tr(\theta)=0$. Lemma~\ref{lem:pencil} gives characteristic polynomial $4^3h(Z/4)$ and~\eqref{eq:aux-invariants}, so the discriminant is $4^6\Delta(F)\ne0$.

If $G$ had a projective rational root, some $0\ne x\in E$ would satisfy $\ell(dx^2)=\ell(\theta dx^2)=0$, by the conic and the second form. In the power basis of $dx^2$ the first equation kills the quadratic coefficient, and then the second the linear one. Thus $dx^2=q\in\Q^\times$, and $q^3$ is a rational square by the norm condition. So $q$ is a rational square, contrary to $[d]\ne1$. A factorization into rational quadratics would give a rational pairing of the roots, hence a rational root of the trace-free cubic by the eigenvalue formula of Lemma~\ref{lem:pencil} (the leading coefficient is nonzero since there is no rational root). This contradicts irreducibility of $h$, so $G$ is irreducible.

Let $p\in S$; then $P$ is integral and invertible at $p$. Multiplication by $\theta$ on $M_p/pM_p$ has minimal polynomial $\bar h$ of degree three, since $M_p$ is free of rank one over $C_p$ (in the regular module $1,\theta,\theta^2$ are independent). So the reduced operator for $G$ has a double and a simple eigenvalue and is not semisimple. By the rank-one calculation of Lemma~\ref{lem:quartic-local}, valid over $\bar\F_p$, this excludes a scalar times the square of a nonsingular quadratic. A triple or quadruple root would give three equal eigenvalues by the root pairing formula, after an $\SL_2$ change over $\bar\F_p$ moving infinity off the roots, which conjugates the operator by the pencil facts; the zero form would give the zero operator. As the discriminant vanishes modulo $p$, the only remaining type is one double and two simple roots. The discriminant valuation and square quotient follow from~\eqref{eq:aux-invariants}.

Finally, a $\GL_2(\Z)$-equivalence of two auxiliary forms conjugates their trace-free operators and preserves $A$ via $S_g$, so they have the same $h$. Transporting by the respective $W$'s gives a rational isometry from $(E,b_d)$ to $(E,b_{d'})$ commuting with $\theta$, hence multiplication by some $z\in E^\times$. Nondegeneracy of $b_1$ gives $d=d'z^2$, so $d=d'$ by our choice of representatives, and $z=\pm1$ as $E$ is a field. At odd $p$ the transported map identifies the lattices, as $P$ and $S_g$ are integral and invertible there. Multiplication by $\pm1$ cannot identify distinct choices at $p\in S$.
\end{proof}

\subsection{Counting the auxiliary orbits}\label{sec:quartic-count}

The Bhargava--Shankar count bounds the auxiliary orbits, which completes the quartic case.

\begin{lemma}\label{lem:aux-count}
At $p\in S$ the local condition of Lemma~\ref{lem:aux-quartics} has density at most
\[
e_p=\frac{1+1/p}{2p^2}.
\]
For fixed $S$, the number of orbits of irreducible integral binary quartics with these conditions and $\max(|I(G)|^3,J(G)^2/4)<C_2B^6$ is at most
\begin{equation}\label{eq:aux-count}
C_3B^5\prod_{p\in S}e_p+o_S(B^5),
\end{equation}
where $C_3$ depends only on~$C_2$.
\end{lemma}

\begin{proof}
The double root is rational over $\F_p$, so divisibility by its squared linear factor leaves at most $(p+1)p^3$ residue forms. At each one of the required type the discriminant has a nonzero partial derivative. Indeed, moving a nonroot to infinity and the double root to zero gives $X^2(aX^2+bX+c)$ with $ac(b^2-4ac)\ne0$. The coefficient of a perturbation of the constant term in the discriminant is $-4c^3(b^2-4ac)\ne0$ (expand $(4I^3-J^2)/27$). Invertible substitution preserves this nonsingularity. Thus lifts modulo $p^2$ and then $p^3$ give probability $1/p$ for divisibility by $p^2$ and then $(p-1)/(2p)$ for a nonzero square quotient, as each new digit is a nonconstant affine function of the lift digits. Multiplying by $(p+1)p^3/p^5$ gives the asserted bound.

We use the invariant-height count of Bhargava and Shankar~\cite[Theorems~2.1 and~2.11 in the arXiv version]{BS}. For irreducible integral binary quartics with $i=0,1,2$ complex root pairs, the number of $\GL_2(\Z)$-orbits of invariant height $\max(|I|^3,J^2/4)<X$ is $c_iX^{5/6}+O_\epsilon(X^{3/4+\epsilon})$, with $c_i=(4,32,8)_i\,\zeta(2)/135$ in order. Invariant congruences modulo finitely many fixed prime powers multiply the main term by their product density, with error $O_{S,\epsilon}(X^{3/4+\epsilon})$. Our conditions are $\GL_2(\Z)$-invariant and defined modulo $p^3$, and the forms of Lemma~\ref{lem:aux-quartics} are irreducible. Summing over signatures with $X=C_2B^6$ and $\epsilon<1/12$ gives~\eqref{eq:aux-count}.
\end{proof}

\begin{proposition}\label{prop:quartic}
We have $G_4(B)\gg B^5$.
\end{proposition}

\begin{proof}
Since $I(F)\ll B^2$ and $J(F)\ll B^3$, an absolute $C_2$ in Lemma~\ref{lem:aux-count} covers every auxiliary form of~\eqref{eq:aux-invariants}. Let $\mathcal H_B$ be the set of resolvents occurring in $\mathcal F(B)$. Lemmas~\ref{lem:aux-quartics} and~\ref{lem:aux-count} imply
\[
2^k\sum_{h\in\mathcal H_B}(|V_h|-1)\le C_3B^5\prod_{p\in S}e_p+o_S(B^5).
\]
All the groups in the sum are finite, since the argument applies to arbitrary finite subsets. Corollary~\ref{cor:quartic-mono} bounds the number of monogenic forms in $\mathcal F(B)$ by $C_1$ times this sum. Subtracting from Lemma~\ref{lem:quartic-family},
\[
\liminf_{B\to\infty}B^{-5}G_4(B)\ge\Bigl(\prod_{p\in S}d_p\Bigr)\Bigl(c_0-C_1C_3\prod_{p\in S}\frac{1+1/p}{2(1-1/p)^3}\Bigr).
\]
Each factor in the last product is less than $3/4$ for $p>25$. As $c_0,C_1,C_3$ are independent of $S$, we may fix $k$ and then $S$ making the right-hand side positive.
\end{proof}

\section{Odd degrees at least five}\label{sec:odd}

We prove Theorem~\ref{thm:main} for odd $n\ge5$. For the family of Lemma~\ref{lem:odd-family}, a hypothetical generator gives, via its power-basis pairing, an integral symmetric $A$ with $T=J^{-1}A$ of characteristic polynomial determined by $f$, whatever the generator's height. At $p\in S=\{3,\ell\}$ the generator permutes residues, forcing the square class of the pairing. We count such $A$ by geometry of numbers and compare with the family.

Write $n=2m+1$, $m\ge2$, $c=m+1$, $d=n(n-1)/2$, $D=d+n$, $a=a_0$. Let $J$ be the antidiagonal identity, $G=\SO(J)$, $\Gamma=G(\Z)$. Use $g\cdot A=g^{-t}Ag^{-1}$ on symmetric matrices, so $J^{-1}A$ transforms by conjugation. Haar measure comes from the invariant differential given at the identity by the strictly upper coordinates of $JZ$ for Lie algebra elements $Z$; symmetric matrices carry Lebesgue measure on their $D$ entries.

\subsection{The family and its local conditions}\label{sec:odd-local}

We define the family and show that its members are maximal and locally monogenic with sign $+1$.

By Bertrand's postulate~\cite{Erdos} choose a prime $m+1<\ell<2(m+1)$; then $5\le\ell\le n$. Put $S=\{3,\ell\}$. Fix $P>\max(n,P_n)$ as in Lemma~\ref{lem:large-p}, sufficiently large depending on $n$. Take a small closed positive-volume box $\mathcal B\subset(-1,1)^{n+1}$, leading coefficient positive and bounded away from zero, with one real root and simple spectrum, the upper-half-plane roots smoothly labelled locally; perturb a suitably scaled $X\prod_{j=1}^m(X^2+jY^2)$.

For each $p\le P$ prescribe $a\equiv1\pmod{p^{2v_p(n)+1}}$, with product $\lambda$ of these leading-coefficient probabilities. For $h(t)=f(t,1)/a$ prescribe there:
\begin{itemize}
\item if $p\notin S$, one fixed monic irreducible reduction of degree $n$;
\item if $p\in S$, the reduction $\bar h=\prod_{r\in\F_p}(t-r)^{e_r}$ with $e_0=n-p+1$ and all other $e_r=1$; if $e_0>1$, also $h(0)\not\equiv0\pmod{p^2}$.
\end{itemize}
Above $P$ impose $p^2\nmid a$ and $p^2\nmid\Delta(f)$. Let $b_p=1-1/p$ if $p\in S$ and $n>p$, else $b_p=1$, and let $\tau_P$ be the product of probabilities above $P$.

\begin{lemma}\label{lem:odd-family}
In $B\mathcal B$ this family has size
\[
\lambda\vol(\mathcal B)B^{n+1}\tau_P\prod_{p\le P}(b_pp^{-n})+o(B^{n+1}),\qquad\tau_P\to1\quad(P\to\infty).
\]
Each form defines a maximal order in a field, and its index form in the basis \eqref{eq:wood-basis} represents $1$ everywhere locally.
\end{lemma}

\begin{proof}
For allowed $a$ the monic coefficient changes are invertible; the extra lift condition removes one in $p$ lifts. Monic irreducibles exist (minimal polynomials of multiplicative generators of $\F_{p^n}$). Lemma~\ref{lem:sieve}, with its optional condition on $a$, gives the count and limit; irreducibility follows modulo $2$.

The leading congruences exclude content primes $p\le P$; a content prime $p>P$ would give $p^{2n-2}\mid\Delta(f)$ by homogeneity, so $f$ is primitive. At $p\le P$ the order is $\Z_p[t]/h$ by Lemma~\ref{lem:wood}. Squarefree reductions give unit discriminant. At a multiple root, coprime-factor Hensel splits off the factor reducing to $t^{e_0}$ and the simple linear factors. The former is Eisenstein by the lift condition, hence maximal: its root has valuation $1/e_0$, so nonzero terms of a power-basis expansion over $\Q_p$ have distinct valuations modulo $\Z$, and integrality forces integral coefficients. Above $P$ maximality follows from the discriminant--index formula and Lemma~\ref{lem:wood}.

For $p\le P$, $ax^n-1$ at $x=1$ has valuation exceeding twice that of its derivative, so has an integral zero by Hensel; for $p>P$ use Lemma~\ref{lem:large-p}. The Veronese identity \eqref{eq:veronese} and the real assertion of Lemma~\ref{lem:wood} give the stated sign.
\end{proof}

\subsection{The pairing attached to a power basis}\label{sec:odd-pairing}

We normalize the power-basis pairing to $J$ and bound the congruence probabilities.

An operator $T$ on an $n$-dimensional vector space over a field is \emph{cyclic} if $v,Tv,\dots,T^{n-1}v$ is a basis for some $v$. For integral operators, cyclicity modulo $p$ refers to the reduction.

\begin{lemma}\label{lem:odd-pairing}
For every monogenic member there is a symmetric integral $A$ such that $T=J^{-1}A$ has irreducible characteristic polynomial
\begin{equation}\label{eq:odd-charpoly}
t^n+C_1t^{n-1}+\dots+C_n=a^{n-1}f(t/a,1),\qquad C_i=a^{i-1}a_i.
\end{equation}
At $p\mid a$ one has $\rank(A\bmod p)\le1$. At $p\le P$ the operator is cyclic modulo $p$. For $p\in S$ the pairing on the resulting module $E=\F_p[t]/\bar h$, with $t$ acting as $T$, is equivalent by multiplication by a unit to $L_t(uv)$, where $L_t$ extracts the coefficient of $t^{n-1}$ in the reduced representative.
\end{lemma}

\begin{proof}
For a power basis in $z$ let $B_z(u,v)=L_z(uv)$, with $L_z$ the top coefficient in that basis. It is anti-triangular with antidiagonal ones, so perfect of determinant $(-1)^m$, with primitive totally isotropic summand spanned by $1,\dots,z^{m-1}$; let $e_1,\dots,e_m$ be a basis. It admits basis matrix $J$: by primitivity and perfection choose $v_i$ with $B_z(e_j,v_i)=\delta_{ij}$. The rank-$2m$ lattice they span has Gram blocks $0,I_m,I_m,C$, $C$ symmetric, so is unimodular of determinant $(-1)^m$. It splits orthogonally; by determinants its rank-one complement is spanned by some $w$ of norm one. Replace $v_i$ by $v_i+t_iw$, with $t_i\in\{0,1\}$ making its norm even, and $w$ by $w-\sum_it_ie_i$, again of norm one and perpendicular to all $v_i,e_i$. Kill the dual Gram block by subtracting integral combinations of the $e_i$ from the $v_i$: write it as $D+D^t$ using half its even diagonal and one triangle, and use the coefficient matrix $D$. Putting $w$ in the middle and the dual vectors in reverse order gives $J$.

Let $A=JT$, with $T$ the self-adjoint multiplication by $a\theta$ of Lemma~\ref{lem:wood}; this gives \eqref{eq:odd-charpoly}. In the Wood basis $(a\theta)\zeta_j=a\zeta_{j+1}-a_j\zeta_1$, $\zeta_n=-a_n$, and $(a\theta)1=\zeta_1$, proving the rank claim. At $p\le P$, $a\equiv1$ and $t=\theta$ generates the reduction.

For $p\in S$ let $E=\prod_r\F_p[\epsilon]/(\epsilon^{e_r})$ with $t=r+\epsilon$. As $z$ generates the reduced and dual-number quotients, it has distinct constants $s_r$, exhausting $\F_p$, and nonzero linear terms $u_r$ when $e_r>1$. Set $u_r=1$ when $e_r=1$. Its characteristic polynomial is $\prod_r(t-s_r)^{e_r}$ by triangularity. By perfection $L_z(v)=L_t(\delta v)$ for a unit $\delta\in E$. On the element supported at $r$ with value $\epsilon^{e_r-1}$, $L_t$ and $L_z$ take values
\[
\frac{1}{\prod_{j\ne r}(r-j)^{e_j}},\qquad\frac{u_r^{-(e_r-1)}}{\prod_{j\ne r}(s_r-s_j)^{e_j}}.
\]
For example, $(t-r)^{e_r-1}\prod_{j\ne r}(t-j)^{e_j}$, of leading coefficient one, vanishes in other components and equals $\epsilon^{e_r-1}\prod_{j\ne r}(r-j)^{e_j}$ in component $r$. For $z$ the constants $s_j$ give the extra factor $u_r^{e_r-1}$ before division. As all $e_j$ are odd, the denominators have square classes $\prod_{j\ne r}(r-j)$ and $\prod_{j\ne r}(s_r-s_j)$, each $-1$ by differentiating $t^p-t$. As $u_r^{e_r-1}$ is a square, $\delta$ has square residues everywhere, hence is a square unit by lifting in $\epsilon$ in odd characteristic. No size bound or sign choice is used.
\end{proof}

Put $\beta_p=\prod_{i=1}^m(1-p^{-2i})$.

\begin{lemma}\label{lem:odd-density}
The modular requirements of Lemma~\ref{lem:odd-pairing} at $p\le P$, including the prescribed characteristic polynomials modulo $p$ but discarding any extra lift, have joint probability in symmetric matrices at most
\begin{equation}\label{eq:odd-sigma}
\sigma=2^{-\sum_{p\in S}(p-1)}\prod_{p\le P}\beta_pp^{-n}.
\end{equation}
\end{lemma}

\begin{proof}
For cyclic $T$ over $\F_p$ with characteristic polynomial $\bar h$ and $v$ as in the definition, by Cayley--Hamilton $P(t)\mapsto P(T)v$ factors through $E=\F_p[t]/(\bar h)$, taking the power basis to the iterates; this identifies the module with $E$, $t$ acting as $T$. It transports $J$ to $L_t(\delta uv)$ for a unit $\delta$: self-adjointness moves polynomials between arguments, and the perfect coefficient pairing gives all functionals. Changing the identification multiplies $\delta$ by a square unit. Each class gives at most one orbit of the full isometry group of $J$, as module isometries intertwine the operators.

Stabilizers are multiplications by units squaring to one. At $p\in S$ at most one class occurs by Lemma~\ref{lem:odd-pairing}, with $2^p$ such units by the product decomposition. At other odd primes $E$ is a field, and at most one of two classes occurs, as their Gram determinants differ by a nonsquare norm (the norm takes a multiplicative generator to a generator); the stabilizer has size two. At $2$ there is one class and trivial stabilizer.

For odd $p$ the full isometry group has order $2p^d\beta_p$; at $2$ the order is $2^d\beta_2$: the group fixes the central vector representing $v\mapsto v^tJv$ over $\F_2$ and acts as the full symplectic group on its complement. In rank $2j+1$ there are $p^{2j}-1$ nonzero isotropic vectors (solve $2x\cdot y+z^2=0$ for $x=0$ and $x\ne0$ separately), each with $p^{2j-1}$ isotropic partners of pairing one (one per line parallel to the first vector in the pairing-one hyperplane). The complement is split with remaining norm one up to squares: nonsingular diagonal ternary forms over odd finite fields are isotropic, as two translates of scaled square sets of size $(p+1)/2$ intersect; split off planes successively and use the determinant. Multiply the pair counts, ending with two choices in rank one. Symplectically, rank $2j$ has $(2^{2j}-1)2^{2j-1}$ pairs.

Divide the orbit bounds by $p^D$ and multiply over $p$.
\end{proof}

\subsection{Real orbits and covolume}\label{sec:odd-real}

We parametrize real orbits and bound the covolume of $\Gamma$.

\begin{lemma}\label{lem:odd-real}
On the characteristic regions \eqref{eq:odd-charpoly} there is a smooth real section $A_*(C)$, bounded by $O(B)$ and scaling by $B$ when the $C_i$ scale by $B^i$. Each fiber is one $G(\R)$-orbit with real stabilizer of size $2^m$, and trivial $\Gamma$-stabilizer for integral $A$ with irreducible characteristic polynomial of $T$. The map $(g,C)\mapsto g\cdot A_*(C)$ has absolute Jacobian one for $dg\,dC$.
\end{lemma}

\begin{proof}
In fixed coordinates splitting $J$ into $m$ planes of signature $(1,1)$ and a positive line, use on each plane the block $\left(\begin{smallmatrix}x&y\\-y&x\end{smallmatrix}\right)$ of $T$ for a root $x+iy$, and the real root on the line; return to the original coordinates and multiply by $J$. Distinct eigenlines are orthogonal for the complex bilinear form, so nondegenerate. A nonreal eigenvector of norm two has real and imaginary parts of norms $1,-1$ and mutual pairing zero; the real line is positive by signature. Transitivity follows, adjusting the determinant by $-I$ if needed. Stabilizers act by signs on the lines, equal on conjugate lines, the real sign forced by the determinant. A rational stabilizer commutes with the irreducible operator, so by cyclicity is multiplication in the field $\Q[T]$. Being self-adjoint and isometric it squares to one; only $+1$ has determinant one.

Over $\C$ use a $J$-orthonormal eigenbasis. This change, and hence its congruence action on symmetric and alternating matrices, has determinant of modulus one (determinant powers $n+1$, $n-1$, by diagonal changes and multiplicativity). Alternating coordinates are those of $JZ$. In the eigenbasis the off-diagonal orbit derivatives are $\pm(\lambda_i-\lambda_j)Z_{ij}$, the diagonal variations $d\lambda_i$. Converting eigenvalues to monic coefficients has the same absolute Vandermonde Jacobian (differentiate $\prod(t-\lambda_i)$ at the roots). These cancel, regardless of off-diagonal section derivatives; invariance gives the claim everywhere.
\end{proof}

\begin{lemma}\label{lem:odd-covolume}
In our normalization,
\begin{equation}\label{eq:odd-volume}
V=\vol(\Gamma\backslash G(\R))\le2\,2^{m-1}(2^m+1)\prod_p\beta_p^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
By the Tamagawa number theorem~\cite{Weil-adeles}, for a nonsingular rational quadratic space of dimension at least three, the adelic quotient of its special orthogonal group has volume two for the product of the local absolute measures of a rational invariant top form (over $\Q$, semisimple case). Here $J$ is split of dimension $n\ge5$, and the Lie coordinates give such a form. A real fundamental set times $\prod_pG(\Z_p)$ injects into this quotient modulo null sets, as rational isometries integral at all finite primes lie in $\Gamma$.

For odd $p$ the volume is $\beta_p$. The finite special group has half the order in Lemma~\ref{lem:odd-density}, by reflection, and lifts surjectively: for an approximate isometry $U$ modulo $p^k$, correction by $U(I+p^kX)$ changes the error divided by $p^k$ by $X^tJ+JX$ modulo $p$, onto symmetric matrices. The limit has determinant one for special reduction. The level-$p^k$ kernel has volume $p^{-kd}$ for $k\ge1$ at odd $p$ and $k\ge2$ at $2$: the Cayley chart $W\mapsto(I+W/2)(I-W/2)^{-1}$ maps $p^k$ times the integral Lie lattice bijectively onto it, with inverse $2(g-I)(g+I)^{-1}$. Its derivative after left translation, $H\mapsto(I+W/2)^{-1}H(I-W/2)^{-1}$, preserves the integral Lie lattice, so the Jacobian is a unit.

At $2$, let $H$ be the span of all coordinates except $c$. The reduction contains the full orthogonal group of $q(x,y)=x\cdot y$ on $H$ modulo $2$, acting trivially on $e_c$. Each such reduction has at least $2^d$ distinct special lifts modulo four lifting all the way. Take an integral block lift $U$ fixing $e_c$ and preserving $H$. Then $U^tJU-J$ vanishes modulo two, and its diagonal modulo four by the quadratic condition. If the error vanishes modulo $2^k$ and its diagonal modulo $2^{k+1}$, correct by $U(I+2^kX)$; let $Y=JX\bmod2$. Off the diagonal the corrections divided by $2^k$ are $Y_{ij}+Y_{ji}$; on it, divided by $2^{k+1}$, they are $Y_{ii}$ for $k\ge2$ and $Y_{ii}+Y_{ci}$ for $k=1$, since $X_i^tJX_i\equiv X_{ci}$ for a column $X_i$. For $k=1$ the central equation is automatic, as initially $Ue_c=e_c$; solve the other diagonals after the off-diagonals. Of the $2^{d+1}$ first corrections exactly half give determinant one modulo four, by varying $Y_{cc}$. For $k\ge2$ all equations are solvable, so these lift to determinant-one isometries.

The split quadratic group just used has order
\[
\prod_{j=1}^m(2^j-1)(2^{j-1}+1)2^{2j-2}=2^d\beta_2/[2^{m-1}(2^m+1)].
\]
In dimension $2j$ the first two factors count nonzero singular vectors (separate $x=0$), the third singular partners (as in Lemma~\ref{lem:odd-density}). The complement remains split: move a singular vector to the first coordinate vector by swapping $x,y$ if needed, applying $(M,M^{-t})$, and adding an alternating matrix times $x$ to $y$ to clear its entries. Its perpendicular modulo itself, the smaller split space, is isometric to the complement of the pair. So the level-four calculation gives volume at least $\beta_2/[2^{m-1}(2^m+1)]$ at $2$, proving \eqref{eq:odd-volume}.
\end{proof}

\subsection{Reduction theory and weights}\label{sec:odd-reduction}

We build a Siegel-type fundamental set, with measure and entry bounds.

\begin{lemma}\label{lem:odd-reduction}
There is a measurable fundamental set $F$ for $\Gamma\backslash G(\R)$ in a region
\[
g^{-1}=k\diag(w)u,\qquad w=(w_1,\dots,w_m,1,w_m^{-1},\dots,w_1^{-1}),\qquad0<w_i\ll_nw_{i+1}\quad(1\le i\le m),
\]
where $k$ is Euclidean orthogonal in $G$ and $u$ is bounded upper unitriangular in $G$. With the compact variables integrated out, the measure is bounded above by a constant times
\begin{equation}\label{eq:odd-haar}
\mathcal H(w)\prod_{i=1}^mdw_i/w_i,\qquad\mathcal H(w)=\prod_{i=1}^mw_i^{n-2i}.
\end{equation}
For $g$ there and $h$ in a fixed compact set of $G(\R)$, every $A=gh\cdot A_*(C)$ from \eqref{eq:odd-charpoly} satisfies $|A_{ij}|\ll Bw_iw_j$.
\end{lemma}

\begin{proof}
In the unimodular Euclidean lattice $g^{-1}\Z^n$ with integral form $J$ choose a shortest nonzero isotropic vector, necessarily primitive. Its $J$-perpendicular modulo its span, with lengths measured by Euclidean projection orthogonal to the vector, is a unimodular lattice with split form in two fewer dimensions. By unimodularity the vector has an integral partner of pairing one; their Gram block, of determinant $-1$, splits integrally. Over $\Q$ the quotient has maximal isotropic dimension one less: intersect a maximal isotropic space with the perpendicular and project (if it contains the vector, take the quotient). Over $\R$ the quotient is modelled by the Euclidean perpendicular to the vector and its $J$-image, stable under the orthogonal involution $J$; the induced form has determinant of modulus one in orthonormal coordinates, so the covolume is one. Iterate to rank one.

The lengths $w_i$ of the chosen vectors are Gram--Schmidt lengths of lifts of a primitive maximal isotropic flag. Each next vector lifts to an isotropic vector of the preceding lattice with component at most $w_i/2$ in the preceding chosen direction, adding a multiple of that vector. So $w_i^2\le w_{i+1}^2+w_i^2/4$ for $i<m$. In the final rank-three lattice $w_m\ll1$: if $w_m>1$, every nonzero vector has length at least one, as nonzero integral norms have absolute value at least one. A covolume-one rank-three lattice with this minimum has three independent bounded vectors. By averaging, some translate of a ball of radius $R$ contains at least its volume in lattice points; if their differences spanned at most a plane, disjoint planar disks of radius $1/2$ would give $O((R+1)^2)$ points, absurd for large fixed $R$. These bounded independent differences have bounded integral Gram matrix; finitely many such matrices occur, each rationally isotropic as the vectors span over $\Q$; an integral zero for each bounds the shortest isotropic length.

Extend the lifted basis of the maximal isotropic space to a $J$-basis as in Lemma~\ref{lem:odd-pairing} (the lattice has determinant $(-1)^m$), choosing the sign of the middle vector for determinant one. This is right multiplication of $g^{-1}$ by an element of $\Gamma$. Euclidean Gram--Schmidt gives the factorization: the first $m$ orthonormal vectors are isotropic, their $J$-images the reversed orthonormal partners, and the positive central line the remaining complement. The flag and its perpendicular flag give an upper triangular factor with positive diagonal reciprocal in reversed positions and central entry one by the form; the compact factor lies in $G$.

Reduce $u$ on the right by integral upper unipotent isometries, superdiagonal by superdiagonal outward; the free changes are antisymmetric under reflection in the antidiagonal. For $i<j$ off the antidiagonal set $N=E_{ij}-E_{n+1-j,n+1-i}$. Right multiplication by $I+2tN+2t^2N^2$, $t\in\Z$, is integral orthogonal ($N^3=0$, $N$ skew-adjoint), changing that pair by opposite even integers, leaving earlier diagonals. Sums in reflected pairs, including twice each fixed entry, are determined and bounded by earlier diagonals via $u^tJu=J$, so all entries are bounded successively. A measurable fundamental subset exists by discreteness: take countably many Borel patches on which the quotient map is injective, discarding covered images.

For Haar measure use coordinates $g=u^{-1}\diag(w)^{-1}k^{-1}$. The upper unipotent, diagonal and compact Lie algebras (dimensions $m^2,m,m^2$) form a direct sum by triangular decomposition. Translating to the identity, unipotent coordinates are conjugated by $\diag(w)$, the diagonal uses logarithmic measure, and compact conjugation has absolute determinant one. At unipotent positions $i<j$, $i+j<n+1$, the weights are $w_i/w_j$, $w_iw_j$ for $1\le i<j\le m$ and $w_i$ for $i\le m$. Their product is \eqref{eq:odd-haar}. Bounded unipotent and compact coordinates have finite measure. By the successive inequalities columns of $g^{-1}$ have lengths $O(w_i)$, as do those of $h^{-1}g^{-1}$ for bounded $h$ in the group, and Lemma~\ref{lem:odd-real} gives the entry bounds.
\end{proof}

\subsection{Rank conditions and the cusp}\label{sec:odd-cusp}

We count matrices of rank at most one modulo each $p\mid a$, including the cusp.

\begin{lemma}\label{lem:odd-rank}
Let $a\asymp B$ be odd and squarefree, coprime to a fixed modulus $M$. Require rank at most one modulo each $p\mid a$, and impose residue classes of probability $\sigma_0$ modulo $M$ in the $D$ coordinates. For a bounded Jordan region $\mathcal E$ the count in $B\mathcal E$ is
\begin{equation}\label{eq:odd-rank-count}
a^{-d}B^D(\sigma_0\vol(\mathcal E)+o(1)),
\end{equation}
uniformly for regions admitting uniform inner and outer grid approximations in a bounded box. For $M=1$, in any box of side bounds $L_i\gg1$ with $L_i\ll B^{1+2\kappa}$, $\kappa=1/(10D)$, the count is
\[
\ll a^{-d}\prod_iL_i+B^{n-1+2\kappa D+o(1)}.
\]
\end{lemma}

\begin{proof}
At $p\mid a$ the rank set consists of zero and the nonzero multiples of $vv^t$ for projective lines $[v]$, so has size $p^n$. Its uniform probability has Fourier coefficients $O_n(1/p)$ at nonzero frequencies: the resulting nonzero quadratic polynomial in $v$ has $O_n(p^{n-1})$ zeros (induct on variables, using the leading coefficient in the last one), and summing over nonzero multiples gives $-1$ on nonvanishing lines and $p-1$ on the others. By the Chinese remainder theorem a frequency of additive order $r\mid a$ has coefficient at most $C_n^{\omega(r)}/r$, $\omega$ counting prime factors. Fixing a residue vector modulo $M$ turns each coordinate into a consecutive interval by an affine map of step coprime to $a$, preserving frequency orders.

For intervals of $N_i$ integers divide character sums by $a$. Frequency zero gives $N_i/a$, and $k/r\ne0$ gives $O(r/(a\min(k,r-k)))$ by geometric summation. Sum absolute products over order exactly $r>1$, allowing the whole grid of denominator $r$ with some nonzero coordinate. The result is
\[
\ll_D(r/a)\log(2a)\Bigl(1+\max_iN_i/a+\log(2a)\Bigr)^{D-1}.
\]
Multiply by the Fourier bound and sum over $r\mid a$, using $\sum_{r\mid a}C_n^{\omega(r)}=a^{o(1)}$ (separate fixed small primes). Fourier inversion multiplies by the rank-set size $a^n$; the constant term is $a^{-d}\prod_iN_i$. This proves the box bound, and \eqref{eq:odd-rank-count} for fixed scaled rectangles after summing over residue vectors, hence in general by grid approximation.
\end{proof}

\begin{lemma}\label{lem:odd-cusp}
For weights as in Lemma~\ref{lem:odd-reduction} let $N_B(w)$ count pairs $(a,A)$ with $a\asymp B$ odd squarefree, $A$ integral symmetric, $|A_{ij}|\le CBw_iw_j$, rank at most one modulo each $p\mid a$, and characteristic polynomial of $J^{-1}A$ irreducible over $\Q$. All implicit bounds and $C$ are fixed. Then
\begin{equation}\label{eq:odd-cusp}
\lim_{R\to\infty}\limsup_{B\to\infty}B^{-n-1}\int_{w_1<1/R}N_B(w)\mathcal H(w)\prod_{i=1}^m\frac{dw_i}{w_i}=0,
\end{equation}
where the integration is subject to the weight inequalities of Lemma~\ref{lem:odd-reduction}.
\end{lemma}

\begin{proof}
For $w_1\ge B^{-\kappa}$ all lengths are $\gg B^{1-2\kappa}$ and $\ll B^{1+2\kappa}$, with product $O(B^D)$ since $\prod w_i=1$. Lemma~\ref{lem:odd-rank} gives $N_B(w)\ll B^{n+1}$, and \eqref{eq:odd-haar} has finite integral with tail tending to zero, as $n-2i>0$ and the first $m$ weights are bounded.

Now let $w_1<B^{-\kappa}$. If $A_{jj}=0$, row $j$ is divisible by $a$, since $A_{jk}^2\equiv A_{jj}A_{kk}\pmod a$ and $a$ is squarefree. If the first $r\le m$ diagonal entries vanish, some $A_{jk}$ with $j\le r$, $k\le n-r$ is nonzero: otherwise $J^{-1}A$ preserves the span of the first $r$ basis vectors, contradicting irreducibility. Then
\[
B\ll a\le|A_{jk}|\ll Bw_rw_{n-r}=Bw_r/w_{r+1}.
\]
So for large $B$ the first $m$ diagonal entries do not all vanish: applying this for $r=1,\dots,m$ would give $w_1\gg1$. For the first nonzero diagonal $u=A_{ii}$, $i\le m$, likewise $w_i\asymp w_1$. Thus $1\le|u|\ll Bw_i^2$ gives $w_1\gg B^{-1/2}$, and all diagonal length bounds are $\gg1$.

Fix $a,i$. Counting diagonal entries independently costs $O(\prod_jBw_j^2)=O(B^n)$. Given the diagonals, square congruences confine each off-diagonal entry to at most $2^{\omega(a)}$ residue classes, costing $\ll B^{o(1)}\max(1,w_jw_k)$ for positions $j<k$. These maxima have product $\ll\mathcal H(w)^{-1}$: for $j<k\le m$ the four positions between the two reciprocal pairs contribute $\ll(w_jw_k)^{-1}w_k/w_j=w_j^{-2}$, using $w_j\ll w_k\ll1$; the center positions contribute $\ll\prod_{j\le m}w_j^{-1}$; each reciprocal pair contributes one. This cancels the Haar weight.

To save more, choose all diagonals except $A_{cc}$ first. Put $h=\gcd(a,u)\le|u|\ll Bw_i^2$; then $h\mid A_{ic}$, costing $O(1+Bw_i/h)$. Next $uA_{cc}\equiv A_{ic}^2\pmod a$ fixes at most one residue modulo $a/h$, leaving $O(h)$ choices for $A_{cc}$. Together they cost $O(h+Bw_i)=O(Bw_1)$ instead of $O(B)$, up to subpower factors; other off-diagonal estimates still apply. Summing over $a,i$ gives
\[
N_B(w)\mathcal H(w)\ll B^{n+1+o(1)}w_1.
\]
On the support each first-half weight lies between a constant times $B^{-1/2}$ and a constant, so the logarithmic volume is $O((1+\log B)^m)$; the factor $w_1<B^{-\kappa}$ beats this and the subpower loss.
\end{proof}

\subsection{Averaging and comparison}\label{sec:odd-average}

We average over the fundamental set and compare with Lemma~\ref{lem:odd-family}.

\begin{lemma}\label{lem:odd-average}
Let $M(B)$ count the monogenic members of the family of Lemma~\ref{lem:odd-family}. Then
\begin{equation}\label{eq:odd-mono}
\limsup_{B\to\infty}B^{-n-1}M(B)\le2^{-m}V\sigma\lambda\vol(\mathcal B).
\end{equation}
\end{lemma}

\begin{proof}
For allowed odd squarefree $a$ let $\mathcal C_a$ be the characteristic region \eqref{eq:odd-charpoly} for the slice $(B\mathcal B)_a$; by the diagonal coefficient change it has $n$-volume $a^d\vol_n((B\mathcal B)_a)$. Count integral matrices with $C\in\mathcal C_a$, irreducibility, the rank conditions at $p\mid a$ and the conditions of Lemma~\ref{lem:odd-density}, all $\Gamma$-invariant. Each monogenic vector contributes at least one orbit for its $a$, and by \eqref{eq:odd-charpoly} $(a,A)$ determines the vector.

Take a small compact coordinate box $K\ni I$ in $G(\R)$ of positive volume and piecewise smooth boundary such that $K^{-1}K$ contains no nonidentity involution (matrices near the identity lack eigenvalue $-1$). By Lemma~\ref{lem:odd-real}, for fixed $g$
\[
(h,C)\mapsto gh\cdot A_*(C),\qquad(h,C)\in K\times\mathcal C_a,
\]
is injective, as nonidentity stabilizers are involutions. Its image $\mathcal E_{g,a}$ has volume $\vol(K)\vol_n(\mathcal C_a)$; let $N(g,a)$ count the above matrices in it.

Each orbit contributes exactly $2^m\vol(K)$ to $\int_FN(g,a)\,dg$: choose a representative $A=u\cdot A_*(C)$ and let $S_C$ be the real stabilizer of $A_*(C)$. As integral stabilizers are trivial, orbit members are indexed bijectively by $\gamma\in\Gamma$. By injectivity the indicator for $\gamma\cdot A$ is $\sum_{s\in S_C}\mathbf 1_K(g^{-1}\gamma us)$. For each $s$, unfolding $\gamma^{-1}F$ gives integral $\vol(K)$ by unimodularity (the adjoint determinant has modulus one, the adjoint action being the action on alternating forms). Nonnegative summation justifies unfolding even before finiteness. Hence
\[
2^m\vol(K)M(B)\le\int_F\sum_aN(g,a)\,dg.
\]

On $w_1\ge1/R$, $g$ lies in a fixed compact set by Lemma~\ref{lem:odd-reduction}. Dropping irreducibility, \eqref{eq:odd-rank-count} applies to $B^{-1}\mathcal E_{g,a}$ with modulus $\prod_{p\le P}p$, coprime to $a$, and probability at most $\sigma$; the normalized parametrization uses $a_i/B$ for $1\le i\le n$ in the fixed box and $C_i/B^i=(a/B)^{i-1}(a_i/B)$. By Lemma~\ref{lem:odd-real} the maps and first derivatives are uniformly bounded on the compact parameter ranges, and as the Jacobian is nonzero the boundary of each image lies in the images of the parameter boundaries, finitely many uniformly Lipschitz patches of dimension $D-1$; subdividing into pieces of diameter $O(\eta)$ bounds the volume of mesh-$\eta$ boundary cubes by $O_R(\eta)$, so the grid requirement holds uniformly. The truncated integral is at most
\[
V\vol(K)\sigma\sum_a\vol_n((B\mathcal B)_a)+o_R(B^{n+1})\le V\vol(K)\sigma\lambda B^{n+1}\vol(\mathcal B)+o_R(B^{n+1}).
\]
The error per $a$ is $o_R(B^n)$; the second inequality drops squarefreeness and sums the slices, with only the fixed leading residue restrictions, as a Riemann sum. On $w_1<1/R$ keep irreducibility, drop the small-prime conditions, and use the bounds of Lemma~\ref{lem:odd-reduction}; by Lemma~\ref{lem:odd-cusp} the normalized integral there has $\limsup$ tending to zero. Let $B\to\infty$, then $R\to\infty$.
\end{proof}

\begin{proposition}\label{prop:odd}
For each fixed odd $n\ge5$, we have $G_n(B)\gg_nB^{n+1}$.
\end{proposition}

\begin{proof}
Dividing \eqref{eq:odd-mono} by the main coefficient of Lemma~\ref{lem:odd-family} and using \eqref{eq:odd-sigma}, \eqref{eq:odd-volume}, the $\limsup$ of the monogenic fraction is at most
\[
(2^m+1)\,2^{-\sum_{p\in S}(p-1)}\Bigl(\prod_{p\in S}b_p^{-1}\Bigr)\frac{\prod_{p>P}\beta_p^{-1}}{\tau_P}.
\]
The sum in the exponent is $\ell+1\ge m+3$, and $\prod_{p\in S}b_p^{-1}\le(3/2)(5/4)=15/8$, so the factors before the final quotient have product at most $75/256$. The quotient tends to one as $P\to\infty$ by Lemma~\ref{lem:odd-family} and $\beta_p=1-O_n(p^{-2})$. Fixing $P$ large leaves $\gg_nB^{n+1}$ nonmonogenic forms, each locally soluble by Lemma~\ref{lem:odd-family}.
\end{proof}

\section{Even degrees at least six}\label{sec:even}

We prove Theorem~\ref{thm:main} for even $n=2m\ge6$. Compared with odd degree there are two difficulties. The factor of two saved by the character condition is cancelled by the order of the orthogonal group, so we attach $2^s$ inequivalent integral models to each monogenic form. The cusp bound needs the second form to have rank at least two on every maximal isotropic space, so we descend to a nonscalar multiplier, even from a generator of scalar type.

Let $N=\binom n2$, $D=n(n+1)/2$ and $d=D-n$. Write $f=\sum_{j=0}^na_jX^{n-j}Y^j$, $a=a_0$, $h(t)=f(t,1)/a$, with the Wood orientation and $I_f$ of Lemma~\ref{lem:wood}. For irreducible $f$ let $K=\Q(\theta)$ with $h(\theta)=0$, and let $L$ extract the $\theta^{n-1}$ coefficient. If $z$ generates the maximal order, with monic polynomial $g$, let $L_z$ extract the $z^{n-1}$ coefficient. The pairing $L(uv)$ is perfect over $\Q$, its matrix being anti-triangular with ones on the antidiagonal, so $L_z(u)=L(\delta u)$ for a unique $\delta\in K^\times$. Call the generator \emph{scalar-type} if $\delta\in\Q^\times K^{\times2}$.

\subsection{The family of binary forms}\label{sec:even-family}

We define the family. The conditions at small primes give local solubility and exclude quadratic subfields, those at $S$ fix the characters of the multiplier, and the test primes $Q$ drive the descent of Section~\ref{sec:even-multiplier}.

\begin{lemma}\label{lem:even-family}
Fix a closed positive-volume rectangular box $U\subset(-1,1)^{n+1}$ about a sufficiently small positive multiple of $X^n+Y^n$, with leading coefficient in $[c,C]\subset(0,1)$ and all roots distinct and nonreal throughout. Fix an integer $P>\max(P_n,N,3)$ from Lemma~\ref{lem:large-p}. For any $s\ge1$ choose a set $S$ of $s$ primes $p>P$, all $1\bmod4$, pairwise quadratic residues of one another. Put $r=v_2(m-1)$. For each $p\in S$ choose a distinct test prime $q_p>P$ outside $S$, congruent to $1$ modulo $2^{r+2}$, for which $p$ is a nonsquare and every other member of $S$ a square. Write $Q=\{q_p:p\in S\}$ and $e=n-1$.

Impose $a\equiv1\bmod p^{2v_p(n)+1}$ at $p\le P$, a fixed nonzero nonsquare residue modulo each $p\in S$, and $a\equiv1\bmod q$ for $q\in Q$; let $\rho$ be the product of these densities. Conditionally on $a$, impose:
\begin{itemize}
\item at $3$ a fixed separable monic reduction of type $(1,n-1)$ (a linear factor times an irreducible factor of degree $n-1$), and at every other prime through $P$, including $2$, a fixed irreducible monic reduction; the product $\sigma_0>0$ of these conditional probabilities depends only on $n,P$;
\item at $p\in S$, for distinct $r_i=0,\dots,m-1$ $(1\le i\le m)$, $h\equiv\prod_i(t-r_i)^2\bmod p$ with every $-h(r_i)/p$ a nonzero square modulo $p$; put $\beta_p=p^{-n}((1-p^{-1})/2)^m$;
\item at $q\in Q$, $h\equiv t^e(t-1)\bmod q$ and $h(0)/q\not\equiv0\bmod q$; put $\beta_q=q^{-n}(1-q^{-1})$;
\item at $p>P$ outside $S\cup Q$, $p^2\nmid a$ and $p^2\nmid\Delta(f)$.
\end{itemize}
Such $S,Q$ exist. The family $\mathcal F_S(B)$ in $BU$ consists of maximal field presentations, $K$ has no quadratic subfield, and $I_f=+1$ is solvable at every place. For a constant $c_0>0$ independent of $S$,
\begin{equation}\label{eq:even-density}
\liminf_{B\to\infty}B^{-n-1}|\mathcal F_S(B)|\ \ge\ c_0\rho\prod_{p\in S\cup Q}\beta_p.
\end{equation}
\end{lemma}

\begin{proof}
For $S$, successively take primes $\equiv1\bmod4\prod_{q\text{ already chosen}}q$ and use quadratic reciprocity. These exist: for $k>1$ and a large multiple $b$ of $k$, $\Phi_k(b)>1$ is prime to $k$ as $\Phi_k(0)=1$, and a prime divisor has $b$ of order $k$ by separability of $T^k-1$ there and its cyclotomic factorization. For $q_p$, use the CRT (a nonsquare residue modulo $p$, residue one modulo the rest of $S$), quadratic reciprocity, and Dirichlet's theorem \cite[Ch.~VI]{Serre}.

The reduction at $2$ gives irreducibility. At exceptional primes $a$ is a unit, so by the triangular Wood basis of Lemma~\ref{lem:wood} the local ring is $\Z_p[\theta]$; separable reductions give unit discriminants. By Hensel lifting, $K\otimes\Q_3=\Q_3\times E$ with $[E:\Q_3]=n-1$. A quadratic subfield would split at $3$ (project to $\Q_3$), giving two summands of dimension $m$ after base change as $K$ has rank $m$ over it, incompatible with the dimensions $1,n-1$.

At $q\in Q$ Hensel factorization gives a linear factor and an Eisenstein factor of degree $e$, since the constant term has valuation one. These give the full rings of integers by the CRT: a root of an Eisenstein polynomial of degree $l$ has valuation $1/l$, so nonzero terms in the power basis have valuations with distinct fractional parts, and integrality forces integral coefficients. Also $f(1,0)\equiv1\bmod q$, so $f(x,0)=1$ lifts by Hensel since $q>n$, giving $I_f=+1$ by Lemma~\ref{lem:wood}.

At $p\in S$, Hensel factorization into monic quadratics lifting the $(t-r_i)^2$ gives Eisenstein polynomials after translation, as $h(r_i)$ has valuation one and the other factors are units; the local ring is again the product of their integer rings. Writing $\pi_i=\theta-r_i$ in factor $i$ and substituting $\theta$ into $h=\prod_j(t-r_j)^2+pH$,
\begin{equation}\label{eq:even-unif}
\pi_i^2/p\equiv\frac{-h(r_i)/p}{\prod_{j\ne i}(r_i-r_j)^2}\pmod{\pi_i},
\end{equation}
a square unit residue. Elsewhere maximality follows from the discriminant--index formula: $\Delta(f)$ is the ring discriminant by Lemma~\ref{lem:wood}, and a nontrivial local index contributes its square.

Through $P$, Hensel's inequality $v_p(a-1)>2v_p(n)$ for $ax^n-1$ at $x=1$ gives $f(x,0)=1$; at large nonexceptional primes use Lemma~\ref{lem:large-p}. Lemma~\ref{lem:wood} then gives index $+1$, as it does over $\R$. For $p\in S$ the residue ring is $\prod_i\F_p[\epsilon_i]/\epsilon_i^2$ with $\theta_i=r_i+\epsilon_i$. For $z_i=s_i+u_i\epsilon_i$ the power determinant of $z$ relative to that of $\theta$ is
\begin{equation}\label{eq:even-det}
\Bigl(\prod_iu_i\Bigr)\prod_{i<j}\Bigl(\frac{s_j-s_i}{r_j-r_i}\Bigr)^4.
\end{equation}
The rows for each factor are evaluation and $u_i$ times derivative; for each pair, subtract the evaluation row at $s_i$ from that at $s_i+t$, divide by $t$ and specialize the ordinary Vandermonde at $t=0$. Take $s_i=r_i$ and $\prod_iu_i=a^{n-1}$, the Wood basis determinant relative to $\theta$-powers. Thus $I_f=1\bmod p$ is solvable, and lifts by scalar variation since the degree $N$ is prime to $p$.

By monic normalization the conditional residue counts do not depend on $a$. At $p\in S$ the values at the $m$ points of the free lift polynomial of degree $<n$ are independent and uniform by interpolation; at $q\in Q$ one free constant term must be nonzero. So the conditional densities are the $\beta_p$. Lemma~\ref{lem:sieve} gives \eqref{eq:even-density} with $c_0=\vol(U)\sigma_0\prod_{p>P}\Pr(p^2\nmid a,\ p^2\nmid\Delta)>0$, since deleting factors only increases the product; all primes in $S\cup Q$ are fixed before the limit.
\end{proof}

\subsection{The pairing and its multiplier}\label{sec:even-multiplier}

We show that a generator yields a multiplier that is not a rational multiple of a square: for even $m$ the characters at $S$ suffice, and in general we descend through powers of the ideal $R+\theta R$.

\begin{lemma}\label{lem:even-character}
For a generator of either integral index sign in Lemma~\ref{lem:even-family}, $\delta$ is a unit in every local factor at $p\in S$. Writing $\delta_i$ for its constant residues and $\chi_p$ for the quadratic character,
\begin{equation}\label{eq:even-char}
\prod_i\chi_p(\delta_i)=\chi_p(a)=-1.
\end{equation}
For even $m$ this excludes scalar type.
\end{lemma}

\begin{proof}
Both coefficient pairings are locally unimodular in their power bases, so $\delta$ is a local unit. For a global generator \eqref{eq:even-det} equals $\pm a^{n-1}$; in particular the $s_i$ are distinct and the $u_i$ nonzero. On $\epsilon_i$ supported on a single factor, $L_z$ reduces to $1/(u_i\prod_{j\ne i}(s_i-s_j)^2)$, because substituting $z$ into the monic polynomial $(t-s_i)\prod_{j\ne i}(t-s_j)^2$ of degree $n-1$ gives the vector supported on the $i$-th factor with value $u_i\prod_{j\ne i}(s_i-s_j)^2\epsilon_i$. For $L$, replace $s_j,u_i$ by $r_j,1$. Thus $\chi_p(\delta_i)=\chi_p(u_i)$, and \eqref{eq:even-det}, $n-1$ odd and $\chi_p(-1)=1$ imply \eqref{eq:even-char}. If $\delta=bv^2$ with $b\in\Q^\times$, $v\in K^\times$, then the valuations of $v$ normalized by the $\pi_i$ are all $-v_p(b)$, so by \eqref{eq:even-unif} all $\delta_i$ have the character of the unit part of $b$. For even $m$ their character product is one, a contradiction.
\end{proof}

\begin{lemma}\label{lem:even-descent}
Suppose $f\in\mathcal F_S(B)$ has a generator of either integral index sign. Let $R=\OO_K$ and $I=R+\theta R$. Then for some $k=(m-1)/2^j$ with $0\le j\le r$ there exists $\gamma\notin\Q^\times K^{\times2}$ with
\begin{equation}\label{eq:even-descent}
\gamma R=I^{2k},\qquad\prod_i\chi_p(\gamma_i)=\chi_p(a)^k\quad(p\in S),
\end{equation}
(residues at the $m$ ramified factors). Moreover the $L$-dual of $R$ is $a^{-1}I^{n-2}$.
\end{lemma}

\begin{proof}
The Wood recurrence $\theta\zeta_j=\zeta_{j+1}-a_j\theta$, $\zeta_n=-a_n$, gives $I=R+\Z\theta$ and $[I:R]=a$, so $\Nm(I)=1/a$. In fact $I^l=R+\sum_{j=1}^l\Z\theta^j$: for $\subset$ write $I^l=\sum_{j=0}^lR\theta^j$ and iterate $\theta R\subset R+\Z\theta$, from the same recurrence; $\supset$ follows from $1,\theta\in I$. As $L$ vanishes on $1,\theta,\dots,\theta^{n-2}$ and $L(R)=a\Z$, $L(I^{n-2})=a\Z$. So $a^{-1}I^{n-2}$, an $R$-module, lies in the $L$-dual $R^*=\{x\in K:L(xR)\subset\Z\}$. In the power basis, $R$ has covolume $a^{n-1}$ and $R^*$ covolume $a^{1-n}$ (the power-basis matrix is perfect). Their ratio $a^{2-2n}$ equals the norm of $a^{-1}I^{n-2}$, proving equality. As $L_z$ is perfect on $R$, $R^*=\delta R$. Thus $\gamma_0=a\delta$ generates $I^{2(m-1)}$.

If $\gamma$ generates $I^{2k}$, then $\Nm_{K/\Q}(\gamma)=a^{-2k}$ as $K$ is totally imaginary. At $p\in S$, $I_p=R_p$ and the norm reduces to $\prod_i\gamma_i^2$ by the dual-number description. Hence $\prod_i\gamma_i=\pm a^{-k}$ modulo $p$, giving \eqref{eq:even-descent} since $-1$ is a square.

At $q\in Q$ let $*$ denote the residue on the simple component $\theta=1$. We claim $(\gamma_0)_*$ is a $2^r$-th power in $\F_q^\times$. In $\F_q[t]/t^e\times\F_q$ write $z=(s+ut+\cdots,s')$; since $z$ generates, $u\ne0$ and $s'\ne s$. In the columns $(z-s)^j$, $0\le j\le e$, the first $e$ rows have a triangular leading block with diagonal $1,u,\dots,u^{e-1}$ and zero last column, and the last entry is $(s'-s)^e$. For $\theta$ this determinant is one. Thus
\[
u^{e(e-1)/2}(s'-s)^e=\pm a^{n-1},\qquad\delta_*=(s'-s)^{-e},
\]
the second by evaluating $L_z$ and $L$ on the simple idempotent, which is $(z-s)^e/(s'-s)^e$ and $\theta^e$ respectively. As $a\equiv1\bmod q$ and $q\equiv1\bmod2^{r+2}$, $(\gamma_0)_*=\pm u^{e(m-1)}$ is a $2^r$-th power.

At step $j$ we have $\gamma_jR=I^{2k}$, $k=(m-1)/2^j$, with all simple residues at $Q$ being $2^{r-j}$-th powers; stop if $\gamma_j$ is nonscalar. Otherwise write $\gamma_j=d_0v^2$ with $d_0$ a signed squarefree integer and $v\in K^\times$. By ideal valuations, every prime dividing $d_0$ has \emph{all} ramification indices even, which can only happen in $S$: through $P$ the field is unramified, at $Q$ it has a simple factor, and elsewhere outside $S$ it is excluded by $p^2\nmid\Delta(f)$. For the last, suppose all ramification indices $e_i$ at $p$ are even, with residue degrees $f_i$. As $R$ is maximal, $R/pR$ modulo its nilradical is the product of residue fields of degrees $f_i$, so the nilradical has dimension $n-\sum_if_i\ge n/2$ by $n=\sum_ie_if_i$. It lies in the radical of the trace pairing, as its elements times any element act nilpotently, with trace zero. Lifting a basis of the nilradical, extended to a residue basis, gives $\ge n/2$ columns divisible by $p$ in the integral trace matrix, contradicting $p^2\nmid\Delta(f)$.

If $j<r$, the simple residues are squares. At $q_p$, $v$ is a unit on that component, so the prescribed characters of the members of $S$, with $-1$ a square, force $p\nmid d_0$. Hence $d_0=\pm1$. Set $\gamma_{j+1}=v$; unique factorization of fractional ideals gives $vR=I^k$. At each simple component $v^2$ is a $2^{r-j}$-th power since $-1$ is one, and both square roots are $2^{r-j-1}$-th powers since $-1$ is too.

If $j=r$, $k$ is odd. At any $p\in S$ the constant residues of $d_0v^2$ are all squares: the other primes in $d_0$ and the sign are squares modulo $p$, and if $p\mid d_0$ the factor $p$ combines with $v^2$ via the square unit $p/\pi_i^2$ of \eqref{eq:even-unif}. This contradicts \eqref{eq:even-descent} since $\chi_p(a)=-1$. So the descent stops with a nonscalar $\gamma$.
\end{proof}

\subsection{Integral models and reduction}\label{sec:even-models}

A generator yields $2^s$ integral pairs $(J,A)$, each with many representatives in a reduced box.

\begin{lemma}\label{lem:even-models}
Let $f\in\mathcal F_S(B)$ have any generator and fix $k,\gamma$ from Lemma~\ref{lem:even-descent}. Order the hyperbolic basis vectors so that $J=\left(\begin{smallmatrix}0&I_m\\I_m&0\end{smallmatrix}\right)$. Then $f$ has at least $2^s$ distinct integral isometry classes of pairs $(J,A)$, $A$ symmetric integral, isometries acting by simultaneous congruence. With $T=J^{-1}A$ they satisfy:
\begin{enumerate}[label=(\arabic*)]
\item\label{it:even-charpoly} The characteristic polynomial is $(4a)^nh(t/(4a))$, with nonleading coefficients $4^ja^{j-1}a_j$. At each $p\mid a$ the rank of $A\bmod p$ is at most one.
\item\label{it:even-local} At each $p\in S\cup Q$, $T/(4a)$ is cyclic modulo $p$ with characteristic polynomial $\bar h$, and its characteristic polynomial satisfies the lift conditions of Lemma~\ref{lem:even-family}. At $p\in S$ the invariant pairing $J$ in a cyclic identification with $\F_p[t]/\bar h$ is $L(\eta uv)$ with $\prod_i\chi_p(\eta_i)=(-1)^{k-m}$ (constant residues), where $L$ is the top coefficient in $t$.
\item\label{it:even-rank} On every rational totally $J$-isotropic $m$-space $W$, $\rank(A|_W)\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathfrak b_p$ be the product of the primes above $p\in S$; thus $\mathfrak b_p^2=pR$ by Lemma~\ref{lem:even-family}. For each squarefree $b\mid\prod_{p\in S}p$ take the lattice $\Lambda_b=I^{m-1-k}\prod_{p\mid b}\mathfrak b_p^{-1}$ with pairing $B_b(u,v)=L((b\gamma/a)uv)$. By Lemma~\ref{lem:even-descent} and $\mathfrak b_p^2=pR$, $(b\gamma/a)\Lambda_b^2=a^{-1}I^{n-2}=R^*$. So $B_b$ is integral and unimodular on $\Lambda_b$: write $(\Lambda_b)_p=wR_p$ with $w$ invertible in $K\otimes_\Q\Q_p$; the $L$-dual of $R_p$ is $(R^*)_p$, since a dual basis for $L(xy)$ remains one after extension of scalars; so the local $B_b$-dual of $(\Lambda_b)_p$ is $(b\gamma/a)^{-1}w^{-1}(R^*)_p$, which the ideal identity makes $wR_p$. Self-duality at all primes means integrality and unimodularity over $\Z$. The lattice is odd: at $2$ it is $R_2$, the multiplier is a unit, and squares exhaust the residue field $\F_{2^n}$, so the nonzero coefficient functional does not vanish on all multiplied squares. Its signature is $(m,m)$, since over $\C^m$ each factor carries a pairing $\operatorname{Re}(cuv)$, $c\ne0$, of signature $(1,1)$.

By the classification of indefinite odd unimodular forms \cite[Ch.~V, \S2]{Serre}, an odd unimodular integral lattice with both signature indices positive is integrally isometric to the diagonal form with that many entries $\pm1$. For such an orthogonal basis $u_i,v_i$ of signs $+,-$, let $\Lambda_b'$ be spanned by $u_i+v_i$ and $(u_i-v_i)/2$; its Gram matrix is $J$.

The lattices agree at odd primes, and $2\Lambda_b'\subset\Lambda_b$, $2\Lambda_b\subset\Lambda_b'$. So multiplication $T$ by $4a\theta$ preserves $\Lambda_b'$, as $a\theta\in R$ preserves $\Lambda_b$. Take $A=JT$, symmetric by self-adjointness. At $p\mid a$ (odd), division by a local ideal generator identifies the lattice with $R_p$; in the Wood basis $(a\theta)\zeta_j=a\zeta_{j+1}-a_j\zeta_1$ with $\zeta_n=-a_n$, while $(a\theta)1=\zeta_1$. This proves the rank assertion, and the characteristic polynomial follows by scaling.

At $p\in S\cup Q$ division by a local ideal generator identifies $T/(4a)$ with multiplication by $\theta$ on $R_p$, cyclic since $a$ is a unit. At $p\in S$ choose this generator $w=1$ if $p\nmid b$ and $w_i=1/\pi_i$ otherwise. Then $bw^2$ has square constant residues by \eqref{eq:even-unif} and mutual residuosity, so $\eta=bw^2\gamma/a$ satisfies the stated character condition by \eqref{eq:even-descent}; changing the cyclic identification multiplies $\eta$ by a unit square.

Distinct $b,b'$ give nonisometric pairs: a rational intertwiner of $T$ is multiplication by some $v\in K^\times$, as $\Q[T]=K$ acts regularly, and by perfection the pairing identity would give $b=b'v^2$, impossible by absence of quadratic subfields and squarefreeness.

Finally, if $A|_W$ has rank at most one, then $\dim(W+TW)\le m+1$ since $W^\perp=W$. Put $W_j=\{u:T^iu\in W,\ 0\le i\le j\}$. The first dimension drop is at most one, and $T$ induces injections $W_j/W_{j+1}\to W_{j-1}/W_j$ for $j\ge1$, so $W_{m-1}$ contains some $u\ne0$. Summing two exponents in $[0,m-1]$ and dropping nonzero rational factors, isotropy gives $L(\gamma u^2\theta^l)=0$ for $0\le l\le2m-2$. By perfection the annihilator of $1,\dots,\theta^{n-2}$ under $L(xy)$ is exactly the scalar line, contradicting $\gamma\notin\Q^\times K^{\times2}$.
\end{proof}

\begin{lemma}\label{lem:even-reduction}
For each class in Lemma~\ref{lem:even-models} there are powers of two $0<x_1\le\dots\le x_m\le1$ such that $\gg_nH(x):=\prod_{i=1}^mx_i^{-2(m-i)}$ distinct matrices of that class satisfy, with $w=(x_1,\dots,x_m,x_1^{-1},\dots,x_m^{-1})$,
\begin{equation}\label{eq:even-box}
|A_{ij}|\le C_*Bw_iw_j.
\end{equation}
Here and below $C_*$ depends only on $n,U$.
\end{lemma}

\begin{proof}
Take a Euclidean metric on the real span in which $B_b(u,v)=\langle Fu,v\rangle$ for an orthogonal involution $F$, and $\|T\|\ll_UB$. Indeed, on $K\otimes\R=\C^m$ the pairing is $\sum_i\operatorname{Re}(c_iu_iv_i)$ with each $c_i\ne0$ (any real linear functional on products has this form). With the squared norm $\sum_i|c_i||u_i|^2$, $F$ acts by conjugation times a unit phase, and $\|T\|=\max_i|4a\theta_i|\ll_UB$ since the coefficients of the monic $h$ are bounded on $BU$.

We reduce $\Lambda_b'$, even unimodular and split over $\Q$, in this metric. In rank $2k$ the Euclidean covolume is one (take determinants). A shortest nonzero integral null vector $e$ has length $y\ll_k1$. A shortest nonzero lattice vector of length $<1$ is null by integrality; otherwise lattice points are at mutual distance at least one. In rank $l=2k$, averaging over a cell, some translate of the ball of radius $R$ contains at least its volume in lattice points, while any affine hyperplane meets it in at most $(2R+1)^{l-1}$ (pack disjoint balls of radius $1/2$). For $R$ large in terms of $l$, differences give $l$ independent lattice vectors of length $\le2R$. Their integral pairing matrix has bounded entries, so takes finitely many values, each split over $\Q$. A fixed nonzero integral null combination for each proves the bound.

The vector $e$ is primitive. The lattice $(e^\perp\cap\Lambda)/\Z e$, with $\perp$ for the pairing, is again even unimodular and rationally split. Indeed, $e$ splits off with a lattice vector pairing to one with it, made null by subtracting half its self-pairing times $e$; and some rational maximal isotropic space contains $e$: intersect any other with $e^\perp$ and adjoin $e$. The quotient metric is that of the Euclidean perpendicular of $e,Fe$, identified with the quotient by projection along $e$; this subspace is $F$-stable, so the metric is compatible. A nonzero null vector of the quotient lifts, by rounding, to a null vector with Euclidean component along $e$ of length $\le y/2$, so has length $\ge\sqrt3\,y/2$.

Iterating, with successive shortest null lengths $y_1,\dots,y_m$, we get a hyperbolic basis $e_i,f_i$ of lengths $\ll_ny_i$ and $\ll_n1/y_i$ respectively. For the lifting, put $y=\|e\|$, $e^*=Fe/y^2$ at one stage. A lattice vector pairing to one with $e$ is $e^*+v+te$ with $v$ transverse to $e,Fe$. Reducing $v$ modulo the quotient lattice with the inductively constructed basis (subtracting integral lifts) makes its norm $O_n(1/y)$, since all later $y_j$ are bounded and $\gg_ny$. Making the vector null as above forces $t=-B_b(v,v)/2$, so this partner has length $O_n(1/y)$. Lift each quotient basis vector $u$ orthogonally to the partner by adding to a lift an integral multiple of $e$: $u-B_b(u,v)e$, of length $O_n(\|u\|)$. This gives the basis (in rank two, with zero transverse space). As $y_{i+1}\ge\sqrt3\,y_i/2$ and $y_i\ll_n1$, the running maxima of the $y_i$ are comparable to the $y_i$; dividing by a fixed upper bound and rounding down dyadically gives ordered $x_i\asymp_ny_i$.

Let $E,F_0$ be the two lists of basis columns. For each upper unitriangular integral $V$ with $|V_{ij}|\le x_j/x_i$ ($i<j$), replace them by $EV,F_0V^{-t}$; expanding in powers of $V-I$ and telescoping weight ratios, $V^{-1}$ satisfies the analogous bounds up to a constant depending on $n$. Next add $(EV)Z$ to the new second list, for each integral skew $Z$ with $|Z_{ij}|\le1/(x_ix_j)$. These distinct basis changes preserve $J$ and keep lengths $O_n(w_i)$, so \eqref{eq:even-box} holds by the operator norm bound; their number is $\gg$
\[
\prod_{i<j}(x_j/x_i)(x_ix_j)^{-1}=H(x).
\]
At most two give the same $A$, as a rational isometry commuting with $T$ multiplies by a field element of square one.
\end{proof}

\subsection{Counting matrices}\label{sec:even-counting}

We bound the number of these matrices: first their local densities, then their number away from the cusp, and finally in the cusp.

\begin{lemma}\label{lem:even-density}
For fixed $a$ as in Lemma~\ref{lem:even-family} and fixed $k$, the fraction of symmetric matrices modulo $\prod_{p\in S\cup Q}p^2$ meeting condition~\ref{it:even-local} of Lemma~\ref{lem:even-models} is at most $\prod_{p\in S\cup Q}\beta_p$.
\end{lemma}

\begin{proof}
Over $\F_p$ identify the space with $D_p=\F_p[t]/\bar h$ via the cyclic operator $T/(4a)$. By self-adjointness an invariant pairing is a functional on products, hence of the form $L(\eta uv)$ as the top-coefficient pairing is perfect; nondegeneracy requires $\eta$ a unit. In each truncated polynomial factor principal units have odd order, so squaring is bijective on them: there are two unit square classes and two square roots of one.

At $p\in S$ the product character allows at most $2^{m-1}$ square classes, each giving at most one orthogonal orbit (an identification matching pairings is an isometry), with stabilizer of order $2^m$ (multiplication by square roots of one). At $p\in Q$ there are two factors, of lengths $e,1$, and relative to $L(uv)$ the determinant changes by the norm of $\eta$, the product of its two constant terms to the odd powers $e,1$. So fixing the determinant square class of $J$ allows just two of the four classes, each with stabilizer of order four. In both cases the number of matrices is at most half the group order.

The split orthogonal group has order $2p^d(1-p^{-m})\prod_{i=1}^{m-1}(1-p^{-2i})$: in dimension $2k$ a nonzero null vector has $(p^k-1)(p^{k-1}+1)$ choices, counting $x\cdot y=0$ separately for $x=0$ and $x\ne0$; its null partner pairing to one has $p^{2k-2}$ choices, since each transverse component determines the remaining coefficient; and the complement is split by the maximal isotropic space argument of Lemma~\ref{lem:even-reduction} over $\F_p$. So at most $p^d$ matrices qualify modulo $p$, out of $p^D$.

Characteristic lifts of cyclic matrices are uniform: for $U'=T/(4a)$ the differential of $\det(tI-U')$ is $-\Tr(\adj(tI-U')\,dU')$. Expanding the inverse at infinity, the coefficient matrices of the adjugate are a triangular change from $1,U',\dots,(U')^{n-1}$, independent by cyclicity; and the trace pairing is perfect on self-adjoint matrices, as the skew-adjoint summand is orthogonal and $p$ odd. Symmetric variations $dA$ give all self-adjoint variations, so the differential is onto the $n$ free coefficients. The lift fraction is therefore exactly $((1-p^{-1})/2)^m$ at $S$ and $1-p^{-1}$ at $Q$, by interpolation as in Lemma~\ref{lem:even-family}. The CRT proves the bound.
\end{proof}

\begin{lemma}\label{lem:even-count}
Let $cB\le a\le CB$ be odd and squarefree, and impose rank at most one modulo each prime dividing $a$. For $x$ as in Lemma~\ref{lem:even-reduction} with $x_1\ge B^{-\kappa}$, $\kappa=1/(10D)$, the number of symmetric matrices in \eqref{eq:even-box} lying also in classes of fraction $\sigma$ modulo a fixed $M$ coprime to $a$ is at most
\begin{equation}\label{eq:even-count}
C_1\sigma B^n+O_{n,U,M}(B^{n-1/2}),
\end{equation}
with $C_1$ independent of $M$. The classes may depend on $a$.
\end{lemma}

\begin{proof}
We detect the rank congruences by additive Fourier inversion. Modulo $p\mid a$ the rank set, of size $p^n$, is zero and the nonzero multiples of $vv^t$, one $v$ per projective line. Its normalized Fourier coefficient at a nonzero frequency is $O_n(1/p)$: summing over multiples gives $-1$ except on the lines of a nonzero quadratic, which number $O_n(p^{n-2})$. This zero bound follows by induction on the number of variables, separating zeros of the leading coefficient in the last variable and using the degree bound in it. By the CRT, modulo $a$ it has size $a^n$ and normalized Fourier coefficients at most $C_n^{\omega(l)}/l$ at order $l\mid a$.

Fix a class modulo $M$ and replace each entry by its progression parameter, in an interval of $N_i$ integers; this affine change preserves frequency orders modulo $a$. In Fourier inversion the zero term is $a^n\prod_i(N_i/a)$, $i$ now running over $D$ coordinates. For frequencies of order $l$ use the full grid of denominator $l$ minus the origin. At $k/l\ne0$ the interval sum divided by $a$ is $O(l/(a\min(k,l-k)))$ by the geometric series, so the sum of absolute products on this grid is
\[
\ll_n(l/a)\log(2a)\Bigl(1+\max_iN_i/a+\log(2a)\Bigr)^{D-1}.
\]
Multiply by $a^nC_n^{\omega(l)}/l$ and sum over $l\mid a$. As $\sum_{l\mid a}C_n^{\omega(l)}=(1+C_n)^{\omega(a)}\ll_{n,\epsilon}a^\epsilon$ (separate small primes), the error is $O_{n,U,M}(B^{n-1+2\kappa(D-1)+o(1)})$ even after summing over the fixed classes. Each original interval has length $\gg B^{1-2\kappa}$, so for $B$ large in terms of $M$ each $N_i$ is at most twice its length over $M$. The lengths have product $O_{n,U}(B^D)$ as $\prod_iw_i=1$; summing zero terms over $\sigma M^D$ classes gives \eqref{eq:even-count}.
\end{proof}

\begin{lemma}\label{lem:even-cusp}
Fix $a$ as in Lemma~\ref{lem:even-count}. For each ordered dyadic $x$ of Lemma~\ref{lem:even-reduction} let $Q_a(x)$ count the matrices in \eqref{eq:even-box} with rank at most one modulo every $p\mid a$, with irreducible characteristic polynomial of $J^{-1}A$ over $\Q$, and with upper left $m\times m$ block of rank at least two over $\Q$. Uniformly in $a$,
\begin{equation}\label{eq:even-cusp}
\sum_{x_1<B^{-\kappa}}Q_a(x)/H(x)=o(B^n).
\end{equation}
\end{lemma}

\begin{proof}
Assume the box contains such a matrix. If $A_{ii}=0$ then the whole $i$-th row is divisible by $a$, since $A_{ij}^2\equiv A_{ii}A_{jj}\bmod a$ and $a$ is squarefree. Choose $0<\lambda<1$ with $C_*\lambda<c$. If $x_i<\lambda$ and $A_{ii}=0$, all first $m$ entries of row $i$ vanish, and $A_{i,m+j}=0$ whenever $x_i/x_j<\lambda$.

Consequently some $A_{rr}\ne0$ with $r\le m$ has $x_r\ll x_1$: take the first $k$ with $x_{k+1}>x_k/\lambda$, using $x_{m+1}=1$; it exists for large $B$ as $x_1<B^{-\kappa}$ and $m$ is fixed. Then $x_k<\lambda$ and $x_k\le\lambda^{1-k}x_1$. If $A_{11},\dots,A_{kk}$ all vanished, $J^{-1}A$ would preserve the span of the first $k$ coordinate vectors, contrary to irreducibility. Thus $1\ll Bx_1^2$ by \eqref{eq:even-box}.

Also $x_m\gg B^{-1/4}$: some $2\times2$ minor of the top block is nonzero, divisible by $a$, and $O(B^2x_m^4)$. So there are $O((1+\log B)^m)$ feasible $x$. For each matrix select distinct $i,j\le m$ with $A_{ii}\ne0$, $x_i\ll x_1$, $x_j\asymp x_m$: take $i=r$, $j=m$ if $r<m$, and $i=m$, $j=m-1$ if $r=m$, since then $x_m=x_r\ll x_1$; there are $O(1)$ index choices.

First count without saving. Each diagonal entry has $O(Bw_l^2)$ choices, as $Bw_l^2\gg1$; given these, each off-diagonal entry lies in at most $2^{\omega(a)}$ classes modulo $a$ by the square congruences. This gives the bound
\begin{equation}\label{eq:even-cusp-trivial}
\ll B^{o(1)}\Bigl(\prod_lBw_l^2\Bigr)\prod_{l<h}\max(1,w_lw_h)=B^{n+o(1)}H(x).
\end{equation}
The identity holds as the bottom off-diagonals give $\prod_ix_i^{-(m-1)}$ and the cross entries $\prod_{i<j}x_j/x_i$. Divisor powers here and below are uniformly $B^{o(1)}$: $\tau(k)\ll_\epsilon|k|^\epsilon$ for $k\ne0$, since $l+1\le p^{\epsilon l}$ for large $p$, the finitely many small primes giving bounded ratios.

To improve \eqref{eq:even-cusp-trivial}, set $t=x_ix_j$, so $B^{-3/4}\ll t\ll B^{-\kappa}$. If $A_{jj}=0$, this alone saves $\gg Bx_j^2\gg B^{1/2}$. Otherwise count $u=A_{ii}$, $v=A_{ij}$, $z=A_{jj}$ together. There are $O(Bt)$ choices for $v$ and $O(1+Bt^2)$ for the integer $k=(uz-v^2)/a$. For each, $uz=v^2+ka\ne0$ is $O(B^2)$, so has $O(B^{o(1)})$ signed factorizations. Relative to their factor $B^2t^2$ in \eqref{eq:even-cusp-trivial}, these three entries contribute
\[
\ll B^{o(1)}\Bigl(t+\frac1{Bt}\Bigr)\ll B^{-\kappa+o(1)}.
\]
Other off-diagonals obey the same bounds given the diagonal. This power saving absorbs the number of dyadic tuples and proves \eqref{eq:even-cusp}.
\end{proof}

\subsection{The comparison with binary forms}\label{sec:even-comparison}

Each form with a generator gives $2^s$ classes, while the total number of classes is $O(|\mathcal F_S(B)|)$; hence few forms have a generator.

\begin{lemma}\label{lem:even-compare}
Let $\mathcal E_S(B)\subset\mathcal F_S(B)$ consist of the forms admitting a generator. There is a finite $C_2$ depending only on $n,U,P$ such that
\begin{equation}\label{eq:even-ratio}
\limsup_{B\to\infty}\frac{|\mathcal E_S(B)|}{|\mathcal F_S(B)|}\le C_22^{-s}.
\end{equation}
\end{lemma}

\begin{proof}
For each such vector choose a generator, the multiplier of Lemma~\ref{lem:even-descent}, and the $2^s$ classes of Lemma~\ref{lem:even-models}. At fixed $a$ a matrix determines the other coefficients by the characteristic polynomial formula, so distinct vectors with that $a$ share no matrix. Assign to each class a tuple $x$ as in Lemma~\ref{lem:even-reduction}; the classes assigned to $x$ number $O(1)$ times the qualifying matrices over $H(x)$.

Irreducibility holds as $4a\theta$ generates $K$, and the top block has rank $\ge2$ by Lemma~\ref{lem:even-models}. Thus the deep tuples contribute $o(B^n)$ per $a$ by Lemma~\ref{lem:even-cusp}. For the rest apply Lemmas~\ref{lem:even-density} and~\ref{lem:even-count} with $M=\prod_{p\in S\cup Q}p^2$, summing over at most $r+1$ possible $k$ (the same $k$ at every prime); the main term constant is independent of $S$. Also $\sum_xH(x)^{-1}$ is bounded: if $x_1=2^{-h}$ there are at most $(h+1)^{m-1}$ choices of the others, and $H(x)^{-1}\le2^{-2(m-1)h}$. The resulting bound per $a$ is
\[
\ll_{n,U}B^n\prod_{p\in S\cup Q}\beta_p+o_S(B^n),
\]
uniformly in $a$. The admissible $a$ are odd, squarefree, and at most $\rho B+O_S(1)$ in number, by their congruences and $0<a<B$. Hence
\[
2^s|\mathcal E_S(B)|\le C_3B^{n+1}\rho\prod_{p\in S\cup Q}\beta_p+o_S(B^{n+1})
\]
with $C_3$ independent of $S$. Dividing by \eqref{eq:even-density} gives \eqref{eq:even-ratio}.
\end{proof}

\begin{proposition}\label{prop:even}
For each fixed even $n\ge6$, we have $G_n(B)\gg_nB^{n+1}$.
\end{proposition}

\begin{proof}
Fix $s$ with $C_22^{-s}<1/2$, then $S$ and $Q$. By \eqref{eq:even-density} and \eqref{eq:even-ratio} the complement of $\mathcal E_S(B)$ in $\mathcal F_S(B)$ has size $\gg_nB^{n+1}$. The assertion follows from Lemma~\ref{lem:even-family}.
\end{proof}

\section{Fields and applications}\label{sec:fields}

We combine the four constructions to prove Theorem~\ref{thm:main}, pass from forms to fields to prove Corollaries~\ref{cor:fields} and~\ref{cor:tower}, and record three further consequences.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:cubic}, \ref{prop:quartic}, \ref{prop:odd} and~\ref{prop:even} give $G_n(B)\gg_n B^{n+1}$ in the four cases. In each case the forms are counted in the original coefficient box. Since $M_n(B)\le(2\lfloor B\rfloor+1)^{n+1}$, the assertion about proportions follows. In degree one the only maximal order is $\Z$, and in degree two any integral basis $1,\omega$ gives $\OO_K=\Z[\omega]$; the forms $X$ and $X^2+Y^2$ give $\Z$ and $\Z[i]$, respectively.
\end{proof}

\subsection{Counting distinct fields}\label{sec:fields-distinct}

We give the passage from forms to fields in some detail, since it applies to any subset of positive lower density in the coefficient box. The idea, as in \cite[Section~7]{BSW}, is to use the shape of the lattice of integers; the identity~\eqref{eq:veronese} gives a short way to bound the number of presentations of one field.

\begin{lemma}\label{lem:fields}
Fix $n\ge3$ and $\eta>0$. Among the forms $f\in\mathcal M_n(B)$ with $|\Delta(f)|\ge\eta B^{2n-2}$, at most $O_{n,\eta}(1)$ give any one isomorphism class of fields.
\end{lemma}

\begin{proof}
Give $K\otimes\R$ the norm $\|u\|^2=\sum_\sigma|\sigma(u)|^2$, summed over all embeddings, and project $\OO_K$ orthogonally off the line spanned by $1$. The resulting lattice has covolume $|\Disc K|^{1/2}/\sqrt n$, since the covolume of $\OO_K$ is $|\Disc K|^{1/2}$ and $1$ is primitive of length $\sqrt n$.

Identify each $R_f$ with $\OO_K$. We claim that every $\zeta_j$ of~\eqref{eq:wood-basis} has norm $O_n(B)$. At an embedding with $|\theta|\le1$ this follows from the defining sum. At the other embeddings use $f(\theta,1)=0$ to write
\[
\zeta_j=-\sum_{i=j}^n a_i\theta^{j-i}.
\]
The projected $\zeta_j$ thus form a basis of vectors of length $O_n(B)$ with covolume $\gg_{n,\eta}B^{n-1}$. By Cramer's rule, every other such basis has bounded integral coordinates relative to a fixed one, so there are only $O_{n,\eta}(1)$ possible projected bases. Two lifts of the same projected basis differ by integral multiples of $1$ and give identical index forms. By~\eqref{eq:veronese} the index form determines $f^{\binom{n-1}2}$, and hence $f$ up to sign.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fields}]
The four constructions give $\gg_n B^{n+1}$ forms with the stated signatures. Since the zero set of $\Delta$ has measure zero in $[-1,1]^{n+1}$, the volume of the region where $|\Delta|<\eta$ tends to zero with $\eta$. By homogeneity and Riemann sums we may therefore discard the forms with $|\Delta(f)|<\eta B^{2n-2}$ for a sufficiently small fixed $\eta$ and retain $\gg_n B^{n+1}$ forms.

We may also require Galois group $S_n$. At every sufficiently large prime, a proportion bounded below in terms of $n$ of all forms have unit leading coefficient and squarefree reduction of type $(n-1,1)$, and likewise for type $(2,1,\ldots,1)$, by the usual count of irreducibles over finite fields. For either type, the Chinese remainder theorem bounds the upper density of the forms that miss it at $k$ fixed large primes by $(1-c_n)^k$ for some $c_n>0$. Letting $k$ tend to infinity shows that almost all forms exhibit both types. The Frobenius elements give an $(n-1)$-cycle and a transposition. Transitivity follows from irreducibility, so the $(n-1)$-cycle gives double transitivity, and the conjugates of the transposition generate $S_n$.

By Lemma~\ref{lem:fields} there remain $\gg_n B^{n+1}$ distinct fields. Since $|\Disc K|=|\Delta(f)|\ll_n B^{2n-2}$, we may take $B=cX^{1/(2n-2)}$ with $c>0$ sufficiently small.
\end{proof}

In fact the Galois closures may be required to be linearly disjoint from any fixed finite extension of $\Q$. To see this, replace the extension by its Galois closure $E$. For $n\ge3$, including $n=4$, every proper normal subgroup of $S_n$ is contained in $A_n$, so a nontrivial intersection would put $\Q(\sqrt{\Delta(f)})$ in $E$. For each of the finitely many quadratic fields $\Q(\sqrt d)$ in $E$, the condition $\Delta(f)\in d\Q^{\times2}$ has density zero: at each sufficiently large prime not dividing $2d$, one of the two squarefree types $(1,\ldots,1)$ and $(2,1,\ldots,1)$ has the wrong discriminant character, since Frobenius acts on the Vandermonde by its sign, and the same Chinese remainder argument applies. In particular, one may choose an infinite sequence of such fields with mutually linearly disjoint Galois closures.

\subsection{Unramified extensions in even degree}\label{sec:fields-unramified}

In even degree the selected primes of Sections~\ref{sec:quartic} and~\ref{sec:even} produce unramified quadratic extensions.

\begin{proof}[Proof of Corollary~\ref{cor:tower}]
Choose the number $s=|S|$ of selected primes as large as desired in the proofs of Propositions~\ref{prop:quartic} and~\ref{prop:even}. In either case the lower bound for the number of forms remains a positive constant times $B^{n+1}$ once $s$ is sufficiently large and $S$ is fixed. Apply the preceding argument to retain $S_n$-fields.

For every $p\in S$ we have $p\equiv1\pmod 4$, and every prime of $K$ above $p$ has ramification index two. In degree at least six this is the Eisenstein factorization of Lemma~\ref{lem:even-family}. In degree four, after an unramified extension splitting the quadratic in~\eqref{eq:quartic-p}, the two translated quadratic factors of Lemma~\ref{lem:quartic-local} are Eisenstein, and unramified base change preserves ramification indices.

It follows that $K(\sqrt p)/K$ is unramified at every place. Indeed, $\Q(\sqrt p)$ has discriminant $p$ and is real. At a place above $p$, dividing $p$ by the square of a uniformizer leaves a unit, and adjoining the square root of a unit in odd residue characteristic gives an unramified or trivial extension. Since a point stabilizer $S_{n-1}$ is maximal in $S_n$, the field $K$ has no quadratic subfield, so no nonempty product of the selected primes is a square in $K$. Their square roots therefore generate an everywhere unramified extension of $K$ with group $(\Z/2\Z)^s$, in which all real places split completely. By class field theory, $\dim_{\F_2}\Cl(K)[2]\ge s$.

Taking $s\ge r$ and $s>2+2\sqrt{n+1}$ suffices for an infinite $2$-class field tower by the Golod--Shafarevich criterion \cite{GS}, in the form \cite[Corollary~4.8]{Vila}. The field count follows from Lemma~\ref{lem:fields} as before.
\end{proof}

\subsection{Families in which most orders are nonmonogenic}\label{sec:fields-most}

The comparisons of Sections~\ref{sec:quartic}--\ref{sec:even} give more if we retain their local conditions.

\begin{corollary}\label{cor:most}
Let $n\ge4$ and $\epsilon>0$. There is a family of integral binary $n$-ic forms of positive lower density in the height box, defined by a scaled real box, finitely many congruences, and squarefreeness conditions away from finitely many primes, in which every form defines a maximal order with no local obstruction to monogenicity. The lower proportion of nonmonogenic orders in this family, counted by their forms, is at least
\[
\begin{cases}
1-\epsilon&\text{if $n$ is even},\\
181/256-\epsilon&\text{if $n$ is odd}.
\end{cases}
\]
In even degree we may also impose the class group and tower conditions of Corollary~\ref{cor:tower}.
\end{corollary}

\begin{proof}
In degree four, divide the upper bound for the monogenic count in the proof of Proposition~\ref{prop:quartic} by the lower bound in Lemma~\ref{lem:quartic-family}; the upper limiting proportion is at most $(C_1C_3/c_0)(3/4)^{|S|}$. In even degree at least six, \eqref{eq:even-ratio} gives $C_22^{-|S|}$. We may take $|S|$ as large as needed before letting $B$ tend to infinity. For the tower assertion we need only check that none of the fields has a quadratic subfield. Lemma~\ref{lem:even-family} excludes quadratic subfields in degree at least six. In degree four the irreducible cubic resolvent gives a transitive action on the three partitions of the four roots into pairs, whereas a quadratic subfield would give an invariant partition.

In odd degree, the proof of Proposition~\ref{prop:odd} bounds the upper limiting monogenic proportion by $75/256$ times a factor tending to one with $P$. Choose $P$ sufficiently large and then keep it fixed.
\end{proof}

The family depends on $\epsilon$. In particular, the even-degree statement does not determine the proportion in the full coefficient box.

\subsection{Thue equations and index equations}\label{sec:fields-thue}

We return to the comparison made in Section~\ref{sec:intro-thue}.

\begin{corollary}\label{cor:thue}
For every $n\ge3$ there are $\gg_n B^{n+1}$ forms counted by $G_n(B)$ with the following properties in the basis~\eqref{eq:wood-basis}. The equation $I_f=1$ is soluble over $\R$ and every $\Z_p$, and neither $I_f$ nor $f$ represents either sign over $\Z$. If $n$ is odd, $f=1$ is also soluble over $\R$ and every $\Z_p$. If $n$ is even, we may instead require that at some prime $p$ the form $f$ represent neither sign over $\Z_p$.
\end{corollary}

\begin{proof}
The assertion about integral values follows from~\eqref{eq:veronese}. For cubics, $I_f=f$ by the same identity. In odd degrees at least five, the proof of Lemma~\ref{lem:odd-family} gives $f=1$ at every finite prime, and the leading coefficient is positive. In degree four take $p=p_*$ in~\eqref{eq:quartic-p}, and in larger even degrees take any $p\in S$ from Lemma~\ref{lem:even-family}. In both cases $\bar f$ is a nonsquare multiple of a square, whereas both $1$ and $-1$ are squares modulo $p$. The local solutions to the full index equation are provided by Lemmas~\ref{lem:quartic-family} and~\ref{lem:even-family}.
\end{proof}

Thus in odd degree one may require that the local solutions of the index equation all lie on the Veronese cone. In even degree we can ensure that at the selected prime neither index equation has a solution of the parametrized form~\eqref{eq:veronese}. Indeed, put $M=\binom{n-1}2$ and require $p\equiv1\pmod{2^{v_2(M)+2}}$. For quartics this is automatic, and in Lemma~\ref{lem:even-family} we may include the extra power of two in the modulus used to choose $S$. Every solution of $u^{2M}=1$ in $\F_p^\times$ is then a square, whereas all nonzero values of $\bar f$ are nonsquares.

\subsection{Generators modulo integers and integral embeddings}\label{sec:fields-embed}

Finally, we restate the conclusion geometrically.

\begin{corollary}\label{cor:embed}
For each $n\ge3$, the fields of Corollary~\ref{cor:fields} may be chosen so that $\Spec\OO_K$ embeds as a closed subscheme of $\PP^1_\Z$ but does not embed as a closed subscheme of $\A^1_\Z$, even though such an affine embedding exists over every $\Z_p$. Moreover, there is a compatible system of generators modulo all positive integers with the same prescribed index sign, and the greatest common divisor of the indices $[\OO_K:\Z[\alpha]]$ over primitive integral elements $\alpha$ is one.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:primitive}, $f$ is primitive, so $S_f$ has finite fibres over $\Z$. Being proper and quasi-finite, it is finite, hence affine and equal to $\Spec R_f$. A closed immersion into the affine line over a ring $A$ amounts to a surjection $A[t]\to\OO_K\otimes A$. The assertions over $\Z$ and $\Z_p$ follow from Lemma~\ref{lem:basis-change} and the local index equations.

Choose one solution at each prime. Their product gives a solution over $\widehat\Z=\prod_p\Z_p$, hence compatible generators modulo every integer $q\ge2$. Any integral lift has determinant congruent to the prescribed sign modulo $q$, so it is primitive as a field generator and its index is prime to $q$. Therefore no prime divides all indices, although every index exceeds one.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{nonmonogenicity}
\end{document}